\documentclass[12pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{listings}
\usepackage[colorlinks=true,urlcolor=blue!70!black,linkcolor=blue!70!black,citecolor=blue!70!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\dd}{\,dz}
\newcommand{\T}{T(h)}
\newcommand{\dimH}{\operatorname{dim}_{\mathrm{H}}}

\lstdefinestyle{pycert}{
  language=Python,
  basicstyle=\linespread{0.94}\ttfamily\scriptsize,
  keywordstyle=\color{blue!70!black}\bfseries,
  commentstyle=\color{green!45!black}\itshape,
  stringstyle=\color{red!60!black},
  numbers=left,
  numberstyle=\tiny\color{gray},
  numbersep=8pt,
  frame=single,
  rulecolor=\color{black!25},
  breaklines=true,
  breakatwhitespace=true,
  showstringspaces=false,
  columns=flexible,
  aboveskip=8pt,
  belowskip=8pt
}

\hypersetup{pdftitle={Sharp scalar bounds for Bourgain's constant in harmonic measure},
            pdfauthor={Ivan Pavlov}}
\title{\bfseries Sharp scalar bounds for\\
Bourgain's constant in harmonic measure}
\author{Ivan Pavlov\thanks{ORCID: \url{https://orcid.org/0009-0007-8035-9871}}}
\date{14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $D_d$ be the supremum of the upper Hausdorff dimensions of harmonic measure in $\R^d$, and let $b_d=d-D_d$ be Bourgain's constant. The scalar reduction of Colbrook and Sadeghi~\cite{CS26} gives $b_d\ge 1-E_{d-1}$, where $E_m$ is the optimum of a variational problem over probability laws on the real line. We determine this optimum for every $d\ge4$ and bound it to within $4.1\times10^{-8}$ for $d=3$.

For $m=d-1\ge3$, we construct weights matching two moments of a comparison function and prove that the two-point example of Colbrook and Sadeghi is optimal. We obtain
\[
  E_m=\frac{m}{(m-1)A_m-1},\qquad
  A_m=\left(\frac{m+1}{m-1}\right)^{m+1}.
\]
In particular, $b_4\ge28/31$, $b_5\ge680/761$ and $b_6\ge633/713$.
In dimension three a linear initial weight gives $b_3>0.920061$.
A dual law with two atoms and a continuous component determined by a Volterra integral equation gives the other side of the estimate
\[
  0.07993895052<E_2<0.079939.
\]

We show that the regular and singular scalar tests of Badger and Jain~\cite{BJ26} are Colbrook--Sadeghi tests. An exact identity gives a strict improvement over the finite-dimensional bounds from their joined weights for all $d\ge3$. Their geometric argument still gives a stronger dimension-independent result. The appendix includes a rational arithmetic certificate for the numerical inequalities used in the proofs.
\end{abstract}



\clearpage
\section{Introduction}\label{sec:intro}

How large can the Hausdorff dimension of harmonic measure be on a domain in $\R^d$? For a domain $\Omega \subsetneq \R^d$ with pole $x \in \Omega$, let $\omega_\Omega^x$ denote harmonic measure on $\partial\Omega$, and let
\[
  \dimH \omega_\Omega^x
  = \inf\bigl\{\dimH A : A \subset \R^d \text{ Borel},\ \omega_\Omega^x(\R^d \setminus A) = 0\bigr\}
\]
be its upper Hausdorff dimension. By Harnack's inequality, $\dimH \omega_\Omega^x$ is independent of the pole $x$. Define
\[
  D_d = \sup_{\Omega, x} \dimH \omega_\Omega^x, \qquad
  b_d = d - D_d, \qquad
  w_d = D_d - (d-1) = 1 - b_d,
\]
where the supremum runs over all domains $\Omega \subsetneq \R^d$ and poles $x \in \Omega$ with nonzero harmonic measure. Here $b_d$ is \emph{Bourgain's constant} (the dimension drop below the ambient dimension $d$), while $w_d$ is \emph{Wolff's constant} (the maximal excess dimension above the $(d-1)$-dimensional boundary of a smooth or Lipschitz domain, where harmonic measure and surface measure are mutually absolutely continuous by Dahlberg's theorem~\cite{Dah77}).

In the plane, Makarov~\cite{Mak85} proved that $\dimH \omega_\Omega = 1$ for every simply connected domain, and Jones and Wolff~\cite{JW88} extended the upper bound $D_2 = 1$ (so $b_2 = 1$ and $w_2 = 0$) to arbitrary planar domains. In higher dimensions $d \ge 3$, the situation is markedly richer. Bourgain~\cite{Bou87} proved that $b_d > 0$ for every $d \ge 3$. On the other hand, Wolff~\cite{Wol95} constructed snowflake domains in $\R^3$ with $\dimH \omega_\Omega > 2$, and Lewis, Verchota, and Vogel~\cite{LVV05} extended this to all $d \ge 3$, establishing $0 < w_d < 1$ (equivalently $0 < b_d < 1$) for every $d \ge 3$. Taking cylindrical products $\Omega \times \R$ shows that $w_d$ is nondecreasing and $b_d$ is nonincreasing in $d$, converging to limits $w_\infty = 1 - b_\infty \in (0, 1)$.

For decades, the size of $b_d$ remained poorly understood quantitatively. Bishop~\cite{Bis92} conjectured $D_d \le d - 1/(d-1)$, and Bishop and Jones asked whether the sharp drop might decay like $b_d = 1/(d-1)$. Explicit lower bounds via refinements of Bourgain's dyadic alternative yielded $b_3 \ge 1.45 \times 10^{-15}$ and $b_4 \ge 2.2 \times 10^{-26}$ (Badger and Genschaw~\cite{BG24}), later improved to $b_3 \ge 10^{-5}$, $b_4 \ge 10^{-7}$, and $b_d \ge (d-1)^{-(2d + 6.12\sqrt{d})}$ (Albert, Badger, and Genschaw~\cite{ABG26}).

In December 2026, two independent preprints transformed the subject by proving a dimension-independent gap:
\begin{itemize}
  \item \emph{Colbrook and Sadeghi}~\cite{CS26} used exact-dimensional equilibrium measures on self-similar sets to approximate general equilibrium measures. A supporting-paraboloid estimate gives $b_d\ge 2/3$. By studying maxima of heat-regularized potentials on expanding balls, they obtained a scalar reduction yielding $w_3<4/49$ and $w_d<e^{-2}$ for $d\ge4$. Their two-point example shows that the limiting scalar bound $e^{-2}$ is sharp.
  \item \emph{Badger and Jain}~\cite{BJ26} developed a variational characterization of $D_d$ on dilation- and recentering-invariant distributions of subharmonic potentials, derived an average level-set curvature identity along gradient trajectories, and proved a contact-transport scalar inequality. They proved both the dimension-independent scalar bound $w_\infty \le e^{-2}$ and---by combining scalar rigidity with a geometric analysis of the transverse Hessian---a strict uniform improvement $w_\infty < e^{-2} - \delta$ for a non-explicit absolute constant $\delta > 0$. In finite dimensions, they proved an analytic bound (Corollary~9.2), a joined-weight refinement (Theorem~9.3), and computer-assisted bounds $w_3 < 0.083$, $w_4 < 0.099$, and $w_5 < 0.107$ (Proposition~D.1).
\end{itemize}

\subsection{Main results}

We determine the scalar optimum of Colbrook and Sadeghi for $d\ge4$ and locate it within an interval of length less than $4.1\times10^{-8}$ in dimension three. We also compare the two families of scalar tests and the resulting finite-dimensional bounds.

Following~\cite[Section~6.3]{CS26}, let $m = d-1 \ge 2$, and let $E_m$ denote the supremum of the scalar variational problem described precisely in Section~\ref{sec:scalar}. The reduction of Colbrook and Sadeghi (\cite[Theorem~1.3, (4.2), Lemmas~4.2--4.3, Proposition~5.1, and Section~6.3]{CS26}) yields $w_d \le E_{d-1}$, equivalently $D_d \le d - 1 + E_{d-1}$ and $b_d \ge 1 - E_{d-1}$. We take this reduction as an input throughout; our contribution is to analyze the scalar problem $E_m$ itself and its relation to the scalar tests of~\cite{BJ26}.

\begin{theorem}[Sharp and nearly sharp scalar bounds]\label{thm:main}
For every integer $m \ge 2$, set $A_m = \bigl((m+1)/(m-1)\bigr)^{m+1}$. For $m\ge3$,
\begin{equation}\label{eq:Em-exact}
  E_m = \frac{m}{(m-1)A_m - 1},
  \qquad
  w_{m+1} \le E_m,
  \qquad
  b_{m+1} \ge 1 - \frac{m}{(m-1)A_m - 1}.
\end{equation}
In particular,
\[
  b_4 \ge \frac{28}{31} > 0.903225,
  \qquad
  b_5 \ge \frac{680}{761} > 0.893561,
  \qquad
  b_6 \ge \frac{633}{713} > 0.887798,
\]
and $E_m$ increases strictly with $m$ toward $e^{-2}$.

In dimension three ($m=2$), the scalar optimum strictly exceeds the two-point lower bound $1/13$. More precisely,
\begin{equation}\label{eq:E2-bracket}
  0.07993895052 < E_2 \le \frac{25064183}{313541397} < 0.079939,
  \qquad
  b_3 \ge \frac{288477214}{313541397} > 0.920061.
\end{equation}
\end{theorem}

The lower bounds on $E_m$ limit what the scalar relaxation can prove. For $d\ge4$ the best lower bound on $b_d$ from this relaxation is $1-E_{d-1}$. In dimension three,
\[
  0.920061<1-E_2<0.92006104948.
\]
The right endpoint bounds the performance of the scalar method. Whether the laws that obstruct stronger estimates can arise from harmonic measure is a separate geometric question. Indeed, the geometric argument in~\cite[Theorem~1.1]{BJ26} yields $b_\infty>1-e^{-2}$.

Our second main result relates the scalar test cones of Colbrook--Sadeghi~\cite{CS26} and Badger--Jain~\cite{BJ26}, and compares Theorem~\ref{thm:main} directly against Badger and Jain's finite-dimensional bounds in~\cite[Section~9 and Appendix~D]{BJ26}. Let $E_N^{\mathrm{BJ}}$ denote the supremum of $w \ge 0$ over probability laws $\pi$ on $\R$ with finite first moment satisfying $w/(1+w) \le \int k\,d\pi(k)$ and all dimension-$N$ Badger--Jain scalar tests $\int J_{C,N}\,d\pi \ge 1/2$ from~\cite[Theorem~6.1]{BJ26} (and hence $\int \Psi_{f,N}\,d\pi \ge 0$ for every admissible singular weight $f$ of~\cite[Lemma~7.1]{BJ26}).

\begin{theorem}[Comparison with Badger--Jain~\cite{BJ26}]\label{thm:bj-comparison}
Let $N = d - 1 \ge 2$ and $\beta = 1 - 1/N$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Inclusion of test cones.} Every regular cap test $1 - 2J_{C,N}$ of~\cite[Theorem~6.1]{BJ26} is a valid Colbrook--Sadeghi test for the allowed weight $G(r) = rF(r)$, and every singular renormalized test $-\Psi_{f,N}$ of~\cite[Lemma~7.1]{BJ26} is a valid Colbrook--Sadeghi test for the weight $G = f$. Consequently,
  \[
    E_N \le E_N^{\mathrm{BJ}} \qquad \text{for every } N \ge 2.
  \]
  In particular, the dimension-three dual law constructed in Section~\ref{sec:obstruction} satisfies every Badger--Jain dimension-$2$ scalar test, so $E_2^{\mathrm{BJ}} \ge E_2 > 0.07993895052$.

  \item[\textup{(b)}] \emph{Strict improvement over Theorem~9.3 of~\cite{BJ26}.} For every $N \ge 2$ and every parameter $M \ge q_N$, the joined balanced weight $f_{N,M}$ of~\cite[Theorem~9.3]{BJ26} satisfies the exact defect identity
  \begin{equation}\label{eq:bj-defect}
    \frac{1 + A_N}{2} - f_{N,M}(0)
    = \int_t^2 \frac{W(r)}{r^2}\Bigl[1 + (rH - 1)\bigl(1 + \tfrac{rH}{N}\bigr)^N\Bigr]\,dr > 0,
  \end{equation}
  where $H = 1/\beta = N/(N-1)$, and the same strict inequality persists in the $M \to \infty$ limit $f_{N,\infty}$. Consequently, for every $d = N + 1 \ge 4$ and every $M \ge q_N$, the expression in~\cite[(9.2)]{BJ26} satisfies
  \[
    E_N < \frac{1}{2\beta f_{N,\infty}(0) - 1} < \frac{1}{2\beta f_{N,M}(0) - 1}.
  \]
  In dimension three ($N=2$), the limit of the expression in~\cite[(9.2)]{BJ26} as $M\to\infty$ satisfies $(2\beta f_{2,\infty}(0) - 1)^{-1} > 0.085033$, strictly weaker than both~\eqref{eq:E2-bracket} ($E_2 < 0.079939$) and~\cite[Proposition~D.1]{BJ26} ($w_3 < 0.083$).

  \item[\textup{(c)}] \emph{High-dimensional behavior of $M_N$.} For the explicit parameter $M_N$ defined by~\cite[(9.9)]{BJ26}, the bound of~\cite[Theorem~9.3]{BJ26} strictly exceeds $e^{-2}$ at $d = 42$ ($N = 41$) and converges to a number in $(0.137884566,0.137884568)$ as $d \to \infty$, whereas $E_{d-1}$ approaches $e^{-2}$ strictly from below.
\end{enumerate}
\end{theorem}

\subsection{Outline of the paper}

Section~\ref{sec:scalar} defines the scalar problem and justifies smoothing weights with a jump. Section~\ref{sec:discovery} motivates the construction and explains the obstruction in dimension three. Sections~\ref{sec:higher-construct} and~\ref{sec:higher-exist} prove~\eqref{eq:Em-exact}. Sections~\ref{sec:d3-upper} and~\ref{sec:obstruction} give the two sides of~\eqref{eq:E2-bracket}. Section~\ref{sec:bj} compares the scalar frameworks and proves Theorem~\ref{thm:bj-comparison}. Appendix~\ref{app:certificate} describes the arithmetic checks and includes the code.

\section{The scalar problem, jumps, and cutoffs}\label{sec:scalar}

Fix an integer $m = d - 1 \ge 2$ and set
\[
  H = \frac{m}{m-1}, \qquad
  C_h(z) = \left(1 + \frac{hz}{m}\right)^m, \qquad
  B_h(z) = \left(1 + \frac{hz}{m}\right)_+^{m-1}.
\]
A pair $(h, t)$ is \emph{admissible} if $h \in \R$, $0 < t \le 2$, and $ht \ge -m$. For each $h \in \R$, let
\[
  \T = \begin{cases}
    2, & h \ge -m/2, \\
    -m/h, & h < -m/2,
  \end{cases}
\]
denote the largest admissible $t$. Notice that $1 + hz/m \ge 0$ for all $z \in [0, t]$ whenever $(h,t)$ is admissible, and $B_h(z) = 0$ for $z \in (\T, 2]$, so $\int_0^{\T} (1 + hz/m)^{m-1} G(z)\dd = \int_0^2 B_h(z) G(z)\dd$.

For a nonnegative weight $G$ on $[0, 2]$, define the scalar functional of~\cite[(5.1)]{CS26} on admissible pairs $(h,t)$ by
\begin{equation}\label{eq:RG}
  R^G(h, t)
  = C_h(t)\left(\frac{1}{t} + h - 1\right) G(t)
    + h\left(1 - \frac{h}{H}\right)\int_0^t B_h(z) G(z)\dd.
\end{equation}
An \emph{allowed weight} is a nonnegative, Lipschitz, piecewise $C^1$ function $G$ on $[0, 2]$ such that $z \mapsto zG(z)$ is nondecreasing on $[0, 2]$ (continued by $2G(2)/z$ for $z > 2$). For $0 < \epsilon < 1$, let $\chi_\epsilon$ denote the continuous piecewise-linear cutoff equal to $0$ on $[0, \epsilon]$, rising linearly to $1$ on $[\epsilon, 2\epsilon]$, and equal to $1$ on $[2\epsilon, 2]$. A continuous function $L : \R \to \R$ of at most linear growth ($|L(h)| \le K(1 + |h|)$) is a \emph{test} if there exist an allowed weight $G$ and a constant $K > 0$ such that
\begin{equation}\label{eq:test}
  R^G(h, t) \ge L(h) \quad \text{and} \quad R^{G\chi_\epsilon}(h, t) \ge -K(1 + |h|)
\end{equation}
for every admissible pair $(h, t)$ and every sufficiently small $\epsilon > 0$.

\begin{definition}[The scalar problem $E_m$, {\cite[Section~6.3]{CS26}}]\label{def:Em}
For $m \ge 2$, $E_m$ is the supremum of all $w \ge 0$ for which there exists a Borel probability measure $\nu$ on $\R$ with finite first moment ($\int_\R |h|\,d\nu(h) < \infty$) satisfying
\[
  \frac{w}{1 + w} \le \int_\R h\,d\nu(h)
  \qquad \text{and} \qquad
  \int_\R L(h)\,d\nu(h) \le 0 \quad \text{for every test } L.
\]
\end{definition}

By~\cite[Theorem~1.3, (4.2), Lemmas~4.2--4.3, Proposition~5.1, and Section~6.3]{CS26}, the dimension of harmonic measure in $\R^d$ ($d = m + 1$) reduces to exact-dimensional equilibrium measures in a separated self-similar class; for each such dimension $s > d - 1$, a weak limit of the normalized level-set curvature laws satisfies the two constraints of Definition~\ref{def:Em} with $w = s - (d-1)$. Consequently $D_d \le d - 1 + E_{d-1}$, i.e.\ $w_d \le E_{d-1}$ and $b_d \ge 1 - E_{d-1}$. In particular, if for every $\delta > 0$ the affine function $L_\delta(h) = ch - e - \delta$ (with $0 < e < c$) is a test, then every law $\nu$ in Definition~\ref{def:Em} obeys $c\,\E_\nu[h] \le e$, whence $w/(1+w) \le e/c$ and
\begin{equation}\label{eq:affine-bound}
  E_m \le \frac{e}{c - e}.
\end{equation}

\subsection{Jump weights, smoothing, and uniform cutoffs}

Every upper bound in this paper uses a discontinuous auxiliary weight $G_u$ that follows a smooth profile $P$ on $[0, u)$ and jumps upward to the reciprocal tail $1/z$ on $[u, 2]$. The next lemma shows that verifying the affine lower bound only before the jump and at the maximal endpoint $\T$ automatically yields valid allowed weights with arbitrarily small loss $\delta > 0$.

\begin{lemma}[Jumps, smoothing, and cutoffs]\label{lem:jump}
Let $0 < u < 2$, and let $P$ be a smooth function on $[0, u]$ such that $z \mapsto zP(z)$ is nonnegative and nondecreasing on $[0, u]$ with $uP(u) < 1$. Define the auxiliary weight
\[
  G_u(z) = \begin{cases}
    P(z), & 0 \le z < u, \\
    1/z, & u \le z \le 2.
  \end{cases}
\]
Let $0 < e < c$, and suppose that
\begin{enumerate}
  \item[\textup{(i)}] $R^{G_u}(h, t) \ge ch - e$ for all admissible $(h, t)$ with $0 < t < u$, and
  \item[\textup{(ii)}] $R^{G_u}(h, \T) \ge ch - e$ for all $h \in \R$ with $\T \ge u$.
\end{enumerate}
Then for every $\delta > 0$, the affine function $L_\delta(h) = ch - e - \delta$ is a test. In particular, $E_m \le e/(c - e)$.
\end{lemma}

\begin{proof}
First, consider any $u' \in [u/2, u]$ and define $G_{u'}$ to equal $P$ on $[0, u')$ and $1/z$ on $[u', 2]$. Because $zP(z)$ is nondecreasing on $[0, u]$, we have $u'P(u') \le uP(u) < 1$, so $zG_{u'}(z)$ is nonnegative and nondecreasing on $[0, 2]$.

On the reciprocal interval $(u',\T)$ use $C_h'=hB_h$ and $C_h(t)=(1+ht/m)B_h(t)$. Differentiating~\eqref{eq:RG} gives
\begin{equation}\label{eq:recip-deriv}
\begin{aligned}
 t^3\partial_t R^{G_{u'}}(h,t)
 &= B_h(t)\bigl[ht+h(h-1)t^2+h(1-h/H)t^2\bigr]\\
 &\quad - C_h(t)\bigl[2+(h-1)t\bigr]\\
 &= C_h(t)(t-2)\le0 .
\end{aligned}
\end{equation}
Since $t \mapsto R^{G_{u'}}(h, t)$ is continuous on $[u', \T]$, it follows that
\begin{equation}\label{eq:tail-reduce}
  R^{G_{u'}}(h, t) \ge R^{G_{u'}}(h, \T) \qquad \text{whenever } u' \le t \le \T.
\end{equation}
On the other hand, if $0 < t < u' \le u$, then $G_{u'} = G_u = P$ on $[0, t]$, so assumption~(i) immediately gives $R^{G_{u'}}(h, t) = R^{G_u}(h, t) \ge ch - e$.

Next, examine the polynomial $Q(h; u') := R^{G_{u'}}(h, 2) - ch + e$ for $h \ge 0$. From~\eqref{eq:RG} and $G_{u'}(2) = 1/2$, $Q(h; u')$ has degree $m + 1$ in $h$, and the coefficient of $h^{m+1}$ is
\begin{align*}
  \frac{1}{2}\left(\frac{2}{m}\right)^m - \frac{m-1}{m^m}\int_0^2 z^{m-1} G_{u'}(z)\dd
  &= \frac{m-1}{m^m}\left(\int_0^2 z^{m-2}\dd - \int_0^2 z^{m-1} G_{u'}(z)\dd\right) \\
  &= \frac{m-1}{m^m}\int_0^{u'} z^{m-2}\bigl(1 - zP(z)\bigr)\dd.
\end{align*}
Since $zP(z) \le uP(u) < 1$ on $[0, u]$, this leading coefficient is strictly positive and bounded below uniformly for $u' \in [u/2, u]$. Because all coefficients of $Q(\cdot\,; u')$ depend continuously on $u' \in [u/2, u]$, there exists $H_0 > 0$ such that $Q(h; u') \ge 0$ for all $h \ge H_0$ and all $u' \in [u/2, u]$.

We claim that for any $\delta > 0$, there exists $\eta \in (0, u/2)$ such that
\begin{equation}\label{eq:perturb}
  R^{G_{u'}}(h, \T) \ge ch - e - \delta
  \qquad \text{for all } u' \in [u - \eta, u] \text{ and all } h \text{ with } \T \ge u'.
\end{equation}
Suppose to the contrary that there exist sequences $u_n' \uparrow u$ and $h_n$ with $T_n := T(h_n) \ge u_n'$ such that $R^{G_{u_n'}}(h_n, T_n) < ch_n - e - \delta$. Since $h_n u_n' \ge -m$ and $u_n' \ge u/2$, we have $h_n \ge -2m/u$; by our choice of $H_0$, we also have $h_n < H_0$. Passing to a subsequence, $h_n \to h_* \in [-2m/u, H_0]$. Then $h_* u = \lim h_n u_n' \ge -m$, so $T(h_*) \ge u$. On the closed set $\{(u', h) \in [u/2, u] \times [-2m/u, H_0] : hu' \ge -m\}$, we have $T(h) \ge u' \ge u/2 > 0$ continuously in $h$, and the reciprocal endpoint formula $G_{u'}(T(h)) = 1/T(h)$ applies throughout (including when $T(h_*) = u$, where in addition $C_{h_*}(T(h_*)) = 0$ since $u < 2$). Moreover $G_{u_n'} \to G_u$ in $L^1([0, 2])$ while $B_{h_n} \to B_{h_*}$ uniformly on $[0, 2]$. Hence
\[
  R^{G_u}(h_*, T(h_*)) = \lim_{n \to \infty} R^{G_{u_n'}}(h_n, T(h_n)) \le ch_* - e - \delta,
\]
contradicting assumption~(ii). Thus~\eqref{eq:perturb} holds for sufficiently small $\eta \in (0, u/2)$.

Now fix $\delta > 0$, choose $\eta \in (0, u/2)$ satisfying~\eqref{eq:perturb}, and define $G$ as the uniform average
\[
  G(z) = \frac{1}{\eta}\int_{u-\eta}^u G_{u'}(z)\,du'
  = \begin{cases}
    P(z), & 0 \le z \le u - \eta, \\
    \dfrac{z - (u - \eta)}{\eta z} + \dfrac{u - z}{\eta} P(z), & u - \eta \le z \le u, \\
    1/z, & u \le z \le 2.
  \end{cases}
\]
Because $u - \eta > u/2 > 0$, $G$ is continuous and bounded on $[0, 2]$, smooth on each of the three closed subintervals $[0, u-\eta]$, $[u-\eta, u]$, and $[u, 2]$ (hence Lipschitz and piecewise $C^1$), and nonnegative with $zG(z)$ nondecreasing (as an average of nondecreasing functions $zG_{u'}(z)$). Thus $G$ is an allowed weight. By linearity of $R^G(h, t)$ in $G$ (for fixed $(h, t)$, the single point $u' = t$ has measure zero), combining assumption~(i), \eqref{eq:tail-reduce}, and~\eqref{eq:perturb} gives
\[
  R^G(h, t) = \frac{1}{\eta}\int_{u-\eta}^u R^{G_{u'}}(h, t)\,du' \ge ch - e - \delta
\]
for every admissible pair $(h, t)$.

Finally, we verify the uniform cutoff bound in~\eqref{eq:test}. For $h \notin (0, H)$, the factor $h(1 - h/H)$ is nonpositive; since $B_h \ge 0$, $G \ge 0$, and $0 \le \chi_\epsilon(z) \le \chi_\epsilon(t) \le 1$ on $[0, t]$, we obtain
\[
  R^{G\chi_\epsilon}(h, t) \ge \chi_\epsilon(t) R^G(h, t) \ge \chi_\epsilon(t)(ch - e - \delta) \ge -c|h| - (e + \delta).
\]
For $0 < h < H$, the integral term in~\eqref{eq:RG} is nonnegative, while $1/t + h - 1 > -1/2 > -1$ and $C_h(t) \le (1 + 2H/m)^m$, so the endpoint term is bounded below by $-(1 + 2H/m)^m \|G\|_\infty > -\infty$. Thus $L_\delta(h) = ch - e - \delta$ is a test for every $\delta > 0$, and~\eqref{eq:affine-bound} gives $E_m \le e/(c - e)$.
\end{proof}

\section{Discovery of the weights and the dimension-three obstruction}\label{sec:discovery}

Before turning to the formal proofs, we explain the conceptual origin of the weights in Sections~\ref{sec:higher-construct}--\ref{sec:d3-upper} and the dual measure in Section~\ref{sec:obstruction}. None of the exploratory observations below is used logically in the proofs, which are completely self-contained.

\subsection{Why the reciprocal tail and the ideal comparison weight arise}

By~\eqref{eq:recip-deriv}, if $G(z)=1/z$ on $[u,2]$, then $R^G(h,t)$ is nonincreasing for $u\le t\le\T$. It therefore suffices to check the endpoint $t=\T$ on this interval.

Second, recall the two-point law of~\cite[Theorem~6.3]{CS26}, which assigns masses proportional to $A_m$ and $1$ at $h = 0$ and $h = H = m/(m-1)$ (both at $t = 2$). Because the integral coefficient $h(1 - h/H)$ in~\eqref{eq:RG} vanishes at $h = 0$ and $h = H$, every weight normalized by $G(2) = 1/2$ satisfies
\[
  R^G(0, 2) = -\frac{1}{4}, \qquad R^G(H, 2) = \frac{A_m}{4}.
\]
Any affine minorant $ch - e$ that matches the two-point bound $E_m \ge m/((m-1)A_m - 1)$ must therefore pass through $(0, -1/4)$ and $(H, A_m/4)$, uniquely fixing
\[
  c = \frac{1 + A_m}{4H}.
\]
To make $R^g(h, \T) = ch - 1/4$ \emph{identically} for every $h$, one asks for $g$ to eliminate the remainder at $t = \T$. Integrating by parts twice in~\eqref{eq:RG} (equivalently, solving Badger and Jain's homogeneous equation $L_m g = 0$ from~\cite[(7.5)]{BJ26}, namely $(m - 1 + z)g'' + (m + 2)g' = 0$, with $g(2) = 1/2$ and $g'(2) = -1/4$) uniquely singles out the ideal comparison weight
\[
  g(z) = \frac{1 + P_m(z)}{4}, \qquad P_m(z) = \left(\frac{m+1}{m-1+z}\right)^{m+1}.
\]
For this $g$, the residual $R^g(h, t) - ch + 1/4$ factors cleanly as $(1 + ht/m)^{m+1} D(t)/t \ge 0$, vanishing at $t = \T$ for every $h$. Admissibility fails because $zg(z)$ attains its maximum strictly before $z = 2$ and then decreases to $2g(2) = 1$.

\subsection{Exploratory linear programming and the dichotomy at \texorpdfstring{$d = 3$}{d = 3}}

After fixing $c=1$, minimizing $e$ subject to $R^G(h,t)\ge h-e$ is a linear program in $e$ and the nonnegative increments of $zG(z)$. We used piecewise linear interpolation of $zG(z)$ and generated constraints on a grid of $(h,t)$ by cutting planes. The results below describe the numerical motivation for the proofs.

\begin{itemize}
  \item \textbf{Dimensions four through six.} At the precision of the discretization, the optimum agreed with the two-point lower bound in all three cases. This suggested seeking a weight with equality at both $0$ and $H$. We chose $kg$ below $u$ and $1/z$ above it. Matching the integrals of these weights against $1$ and $B_H$ makes the terminal error stationary at both curvatures. The signs of the difference from $g$ then permit a secant-line argument.
  \item \textbf{Dimension three.} The numerical estimates of $e/(c-e)$ stabilized near $0.079939$. A slowly increasing initial weight followed by a jump near $0.0728$ suggested the linear choice in Section~\ref{sec:d3-upper}. The discrete dual solutions concentrated near a positive curvature with $t=2$ and a negative curvature with $t=-2/h$. A small amount of mass at large positive curvatures lay near $ht=1$. This suggested constructing a continuous component on that curve. Section~\ref{sec:obstruction} gives an explicit law and checks it against every allowed weight.
\end{itemize}

\subsection{Why the two-point bound fails structurally in dimension three}

In retrospect, there is a three-line algebraic reason why the two-point bound $E_2 \ge 1/13$ cannot be attained by any allowed weight in dimension three.

\begin{proposition}[Cubic degree obstruction at $m = 2$]\label{prop:cubic-obstruction}
For $m = 2$, no allowed weight $G$ (not identically zero) satisfies $R^G(h, 2) \ge c(h - 1/14)$ for all $h \ge -1$ with any constant $c > 0$.
\end{proposition}

\begin{proof}
Rescaling $G$, we may assume $G(2) = 1/2$. Since $zG(z)$ is nondecreasing on $[0, 2]$, we have $zG(z) \le 1$ on $[0, 2]$, and because $G$ is bounded near $0$, $zG(z) \to 0$ as $z \downarrow 0$. Hence
\[
  B := 1 - \frac{1}{2}\int_0^2 zG(z)\dd = \frac{1}{2}\int_0^2 \bigl(1 - zG(z)\bigr)\dd > 0.
\]
Suppose $R^G(h,2)\ge c(h-1/14)$ on $[-1,\infty)$. Evaluating at $0$ and $2$ gives $-1/4\ge-c/14$ and $27/4\ge27c/14$, so $c=7/2$. The polynomial $Q(h)=R^G(h,2)-7h/2+1/4$ is therefore nonnegative and vanishes at two interior points. Both roots have even multiplicity. But~\eqref{eq:d3-t2} gives a cubic with leading coefficient $B/2>0$, a contradiction.
\end{proof}

Equivalently, in the two-moment construction of Section~\ref{sec:higher-construct}, when $m = 2$ the second test function $B_H(z) = 1 + z$ has degree $m - 1 = 1$, so the second moment $\int_0^2 z(G_u - g)\dd = -\int_0^u (1 - kzg)\dd$ is strictly negative whenever $0<k<1$ and $kzg(z)\le1$ on $[0,u]$. For $m \ge 3$, by contrast, $\deg R^G(h, 2) = m + 1 \ge 4$ accommodates double roots at both $h = 0$ and $h = H$, and the two-moment construction succeeds across every dimension $d \ge 4$.

\section{The two-moment comparison weight for \texorpdfstring{$m \ge 3$}{m >= 3}}\label{sec:higher-construct}

In Sections~\ref{sec:higher-construct} and~\ref{sec:higher-exist}, assume $m \ge 3$. Recall $H = m/(m-1)$ and $A_m = \bigl((m+1)/(m-1)\bigr)^{m+1}$. Set
\[
  c = \frac{1 + A_m}{4H} = \frac{m-1}{4m}(1 + A_m),
\]
and define on $[0, 2]$ the smooth functions
\[
  P_m(z) = \left(\frac{m+1}{m-1+z}\right)^{m+1}, \qquad
  g(z) = \frac{1 + P_m(z)}{4}, \qquad
  D(z) = \frac{1 + (1 - z)P_m(z)}{4}.
\]

\begin{lemma}[Properties of the ideal weight $g$]\label{lem:ideal-g}
For every $m \ge 3$:
\begin{enumerate}
  \item[\textup{(a)}] For every $z \in [0, 2]$, $P_m(z)$ decreases strictly with $m$ (for $z < 2$) and satisfies $P_m(z) \ge \exp(2-z)$. Moreover,
  \[
    \int_0^2 g(z)\dd = c > \frac{1 + \exp(2)}{4} > 2.
  \]
  \item[\textup{(b)}] For every admissible pair $(h, t)$,
  \begin{equation}\label{eq:Rg-factor}
    R^g(h, t) - ch + \frac{1}{4} = \frac{(1 + ht/m)^{m+1}}{t} D(t).
  \end{equation}
  The function $D$ is strictly convex and strictly decreasing on $[0, 2]$ with $D(2) = 0$. In particular, $R^g(h, t) \ge ch - 1/4$ throughout, with equality at $t = \T$ for every $h \in \R$.
  \item[\textup{(c)}] There is a unique $r \in (0, 2)$ such that $rg(r) = 1$. The product $zg(z)$ increases strictly on $[0, r]$ (and slightly beyond $r$), is strictly less than $1$ on $[0, r)$, and exceeds $1$ on $(r, 2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $z \in [0, 2]$, writing $x = (2 - z)/(m + 1) \in [0, 2/(m+1)]$ and expanding $-\log(1 - x) = \sum_{k=1}^\infty x^k/k$ gives
\begin{equation}\label{eq:Pm-series}
  \log P_m(z)
  = -(m + 1)\log\left(1 - \frac{2 - z}{m + 1}\right)
  = (2 - z) + \sum_{k=2}^\infty \frac{(2 - z)^k}{k(m + 1)^{k-1}}.
\end{equation}
Each term with $k \ge 2$ is nonnegative and decreases strictly in $m$ for $z < 2$, proving $P_m(z) \ge \exp(2-z)$ (strictly for $z < 2$) and the monotonicity in $m$. Direct integration gives
\[
  \int_0^2 P_m(z)\dd
  = \frac{(m+1)^{m+1}}{m}\Bigl[(m-1)^{-m} - (m+1)^{-m}\Bigr]
  = \frac{m-1}{m} A_m - \frac{m+1}{m},
\]
whence $\int_0^2 g = \frac{1}{4}(2 + \frac{m-1}{m}A_m - \frac{m+1}{m}) = \frac{m-1}{4m}(1 + A_m) = c$. Since $g(z) > (1 + \exp(2-z))/4$ on $[0, 2)$, integrating yields $c > \int_0^2 (1 + \exp(2-z))/4\dd = (1 + \exp(2))/4 > 2$ (as $\exp(2) > 7$).

(b) On $[0, t]$, we have $C_h'(z) = hB_h(z)$ and, since $[(m-1+z)P_m(z)]' = -mP_m(z)$ and $C_h(z) = (1 + hz/m)B_h(z)$,
\begin{align*}
  \bigl[C_h(z)(m - 1 + z)P_m(z)\bigr]'
  &= \bigl[h(m - 1 + z) - m(1 + hz/m)\bigr]B_h(z)P_m(z) \\
  &= \bigl((m - 1)h - m\bigr)B_h(z)P_m(z).
\end{align*}
Observing that $h(1 - h/H) = -(h/m)((m-1)h - m)$, we integrate both parts of $4g = 1 + P_m$ in~\eqref{eq:RG}:
\begin{align*}
  4h\left(1 - \frac{h}{H}\right)\int_0^t B_h(z)g(z)\dd
  &= \left(1 - \frac{h}{H}\right)\bigl(C_h(t) - 1\bigr) \\
  &\quad - \frac{h}{m}\Bigl[C_h(t)(m - 1 + t)P_m(t) - (m - 1)A_m\Bigr] \\
  &= 4ch - 1 + C_h(t)\left[1 - \frac{h}{H} - \frac{h(m - 1 + t)}{m} P_m(t)\right].
\end{align*}
Adding the endpoint term $C_h(t)(1/t + h - 1)(1 + P_m(t))$ and simplifying
\[
  \frac{1}{t} + h - 1 + 1 - \frac{h}{H} = \frac{1 + ht/m}{t},
  \qquad
  \frac{1}{t} + h - 1 - \frac{h(m-1+t)}{m} = \frac{(1 - t)(1 + ht/m)}{t}
\]
gives $4R^g(h, t) = 4ch - 1 + (1 + ht/m)^{m+1}[1 + (1 - t)P_m(t)]/t$, which is~\eqref{eq:Rg-factor}.

Differentiating $D$ using $P_m'(z) = -(m+1)P_m(z)/(m-1+z)$ gives
\[
  D'(z) = -\frac{m(2 - z)P_m(z)}{4(m - 1 + z)}.
\]
Thus $D'(z) < 0$ on $[0, 2)$, and $-D'(z)$ is a product of three positive strictly decreasing functions on $[0, 2)$, so $D''(z) > 0$ there. Since $P_m(2) = 1$, we have $D(2) = 0$. Therefore $(1 + ht/m)^{m+1}D(t)/t \ge 0$ on all admissible pairs and vanishes at $t = \T$ (at $t = 2$ because $D(2) = 0$, and at $t = -m/h$ because $1 + ht/m = 0$).

(c) Put $\phi(z) = 4zg(z) = z + zP_m(z)$. Differentiating twice gives
\[
  \phi'(z) = 1 + \frac{m - 1 - mz}{m - 1 + z}P_m(z),
  \qquad
  \phi''(z) = \frac{(m + 1)\bigl(mz - 2(m - 1)\bigr)}{(m - 1 + z)^2}P_m(z).
\]
Thus $\phi'(2) = 0$, while $\phi''$ is strictly negative on $[0, 2/H)$ and strictly positive on $(2/H, 2]$. Consequently $\phi'$ decreases strictly on $[0, 2/H]$ and increases strictly on $[2/H, 2]$ to $\phi'(2) = 0$, so $\phi' < 0$ on $[2/H, 2)$. Since $\phi'(0) = 1 + A_m > 0$, $\phi'$ has a unique zero $z_* \in (0, 2/H)$. Therefore $\phi$ increases strictly from $\phi(0) = 0$ to $\phi(z_*) > \phi(2) = 4$ and then decreases strictly to $\phi(2) = 4$. Hence there is a unique $r \in (0, z_*)$ with $\phi(r) = 4$, i.e.\ $rg(r) = 1$, and all assertions of~(c) follow.
\end{proof}

Put $f(z) = 1/z - g(z)$ on $(0, 2]$. By Lemma~\ref{lem:ideal-g}(c), $f > 0$ on $(0, r)$ and $f < 0$ on $(r, 2)$. We now repair the non-monotonicity of $zg(z)$ near $2$ by scaling $g$ on $[0, u)$ and switching to $1/z$ on $[u, 2]$.

\begin{proposition}[Two-moment sufficient condition]\label{prop:two-moments}
Let $m \ge 3$, and suppose there exist $u \in (0, r)$ and $k \in (0, 1)$ such that the auxiliary weight
\[
  G_u(z) = \begin{cases}
    kg(z), & 0 \le z < u, \\
    1/z, & u \le z \le 2,
  \end{cases}
\]
and the difference $F := G_u - g$ satisfy
\begin{equation}\label{eq:two-moments}
  \int_0^2 F(z)\dd = 0, \qquad
  \int_0^2 B_H(z) F(z)\dd = 0, \qquad
  \frac{c(1 - k)}{k} < D(u).
\end{equation}
Then $G_u$ satisfies the hypotheses of Lemma~\ref{lem:jump} with $e = 1/4$ and $c = (1 + A_m)/(4H)$, and hence $E_m \le m/((m-1)A_m - 1)$.
\end{proposition}

\begin{proof}
Take $P = kg$ on $[0, u]$. By Lemma~\ref{lem:ideal-g}(c), $zP(z) = kzg(z)$ is smooth, nonnegative, and strictly increasing on $[0, u]$, with $uP(u) = kug(u) < rg(r) = 1$.

\emph{Check~(i): before the jump ($0 < t < u$).} Since $G_u = kg$ on $[0, t]$, identity~\eqref{eq:Rg-factor} gives
\[
  R^{G_u}(h, t) - ch + \frac{1}{4}
  = k R^g(h, t) - ch + \frac{1}{4}
  = \frac{1 - k}{4} - (1 - k)ch + k\,\frac{(1 + ht/m)^{m+1}}{t} D(t).
\]
For $h \le 0$, every term on the right is nonnegative (with $(1 - k)/4 > 0$). For $h > 0$, the binomial bound $(1 + ht/m)^{m+1} > ht$ and monotonicity $D(t) > D(u)$ yield
\[
  k\,\frac{(1 + ht/m)^{m+1}}{t} D(t) > kh D(u) > (1 - k)ch
\]
by the third condition in~\eqref{eq:two-moments}, so $R^{G_u}(h, t) > ch - 1/4$ for all admissible pairs with $0 < t < u$.

\emph{Check~(ii): at the maximal endpoint $\T \ge u$.} By Lemma~\ref{lem:ideal-g}(b), $R^g(h, \T) = ch - 1/4$, so linearity gives
\[
  R^{G_u}(h, \T) - ch + \frac{1}{4} = R^{G_u}(h, \T) - R^g(h, \T) = R^F(h, \T).
\]
The endpoint term of $R^F(h, \T)$ vanishes identically: if $h \ge -m/2$, then $\T = 2$ and $F(2) = 1/2 - g(2) = 0$; if $h < -m/2$, then $\T = -m/h$ and $C_h(\T) = 0$. Therefore
\begin{equation}\label{eq:RF-terminal}
  R^{G_u}(h, \T) - ch + \frac{1}{4}
  = h\left(1 - \frac{h}{H}\right)\int_0^2 B_h(z) F(z)\dd.
\end{equation}
If $h = 0$ or $h = H$, the right-hand side is zero. Otherwise, introduce the strictly increasing smooth change of variable $y = B_H(z) = (1 + z/(m-1))^{m-1}$ mapping $[0, 2]$ onto $[1, y_{\max}]$, and write $\Phi_h(y) := B_h(z(y))$. Where $1 + hz/m > 0$, the chain rule gives
\[
  \Phi_h'(y) = \frac{B_h'(z)}{B_H'(z)}
  = \frac{h}{H}\left(\frac{1 + hz/m}{1 + Hz/m}\right)^{m-2}.
\]
Because $m \ge 3$ (so $m - 2 \ge 1$) and
\[
  \frac{d}{dz}\left(\frac{1 + hz/m}{1 + Hz/m}\right) = \frac{h - H}{m(1 + Hz/m)^2},
\]
the second derivative $\Phi_h''(y)$ on $\{1 + hz/m > 0\}$ has the exact sign of $h(h - H)$.
\begin{itemize}
  \item For $h > H$, $1 + hz/m > 0$ on $[0, 2]$ and $\Phi_h$ is convex.
  \item For $0 < h < H$, $1 + hz/m > 0$ on $[0, 2]$ and $\Phi_h$ is concave.
  \item For $h < 0$, $\Phi_h'$ is negative and strictly increasing on $[1, y(\T))$, and if $\T < 2$, then $\Phi_h(y(\T)) = 0$ and $\Phi_h'(y(\T)-) = 0$ (since $m - 2 \ge 1$), matching the constant zero extension on $[y(\T), y_{\max}]$ in $C^1$. Hence $\Phi_h'$ is nondecreasing on all of $[1, y_{\max}]$, so $\Phi_h$ is convex.
\end{itemize}

Now let $L_h(y)$ be the affine secant function of $y$ interpolating $\Phi_h$ at $y_1 = B_H(u)$ and $y_2 = B_H(r)$ (note $y_1 < y_2$ as $u < r$). By the two moment conditions in~\eqref{eq:two-moments}, $\int_0^2 L_h(B_H(z)) F(z)\dd = 0$, so
\[
  \int_0^2 B_h(z) F(z)\dd = \int_0^2 \bigl(\Phi_h(B_H(z)) - L_h(B_H(z))\bigr) F(z)\dd.
\]
Observe the sign pattern of $F$: $F = (k - 1)g < 0$ on $[0, u)$, $F = f > 0$ on $(u, r)$, and $F = f < 0$ on $(r, 2)$, giving signs $-, +, -$.
\begin{itemize}
  \item When $h < 0$ or $h > H$, $\Phi_h$ is convex, so $\Phi_h - L_h$ is nonnegative on $[1, y_1] \cup [y_2, y_{\max}]$ and nonpositive on $[y_1, y_2]$ (signs $+, -, +$). Thus the product $(\Phi_h(B_H) - L_h(B_H))F$ is nonpositive everywhere, giving $\int_0^2 B_h F \le 0$. Since $h(1 - h/H) < 0$, \eqref{eq:RF-terminal} is nonnegative.
  \item When $0 < h < H$, $\Phi_h$ is concave, reversing both signs: $(\Phi_h(B_H) - L_h(B_H))F \ge 0$ everywhere, $\int_0^2 B_h F \ge 0$, and $h(1 - h/H) > 0$, so~\eqref{eq:RF-terminal} is again nonnegative.
\end{itemize}
Lemma~\ref{lem:jump} now gives $E_m \le (1/4)/(c - 1/4) = m/((m - 1)A_m - 1)$.
\end{proof}

\section{Existence of the two moments for every \texorpdfstring{$m \ge 3$}{m >= 3}}\label{sec:higher-exist}

We now show that every dimension $m \ge 3$ admits a pair $(u, k)$ satisfying~\eqref{eq:two-moments}, completing the proof of~\eqref{eq:Em-exact}.

Define $I(u) = \int_u^2 f(z)\dd = \log(2/u) - \int_u^2 g(z)\dd$ on $(0, 2]$. Since $f > 0$ on $(0, r)$ and $f < 0$ on $(r, 2)$, we have $I(r) < 0$, $I'(u) = -f(u) < 0$ on $(0, r)$, and $I(0+) = +\infty$. Thus $I$ has a unique zero $s \in (0, r)$, with $I > 0$ on $(0, s)$ and $I < 0$ on $(s, r]$.

For $u \in (0, s]$, the first moment condition $\int_0^2 F = -(1-k)\int_0^u g + I(u) = 0$ uniquely determines
\[
  1 - k(u) = \frac{I(u)}{\int_0^u g},
  \qquad
  k(u) = \frac{\int_0^u g - I(u)}{\int_0^u g} = \frac{c - \log(2/u)}{\int_0^u g}.
\]
In particular, for $u \in (0, s)$ we have $k(u) < 1$ automatically, and $k(u) > 0$ holds if and only if $c > \log(2/u)$; in that case the third condition in~\eqref{eq:two-moments} simplifies (after cancelling $\int_0^u g$) to
\begin{equation}\label{eq:early-simplified}
  \frac{c\bigl(1 - k(u)\bigr)}{k(u)} = \frac{c\,I(u)}{c - \log(2/u)} < D(u).
\end{equation}
Substituting $1 - k(u)$ into the second moment $\int_0^2 B_H F$ yields the continuous function
\[
  J(u) := \int_0^2 B_H(z) F(z)\dd
  = \int_u^2 \bigl(B_H(z) - \overline{B}_u\bigr) f(z)\dd,
  \qquad
  \overline{B}_u := \frac{\int_0^u B_H(z) g(z)\dd}{\int_0^u g(z)\dd}.
\]
At $u = s$, because $I(s) = \int_s^2 f = 0$, we may replace the constant $\overline{B}_s$ by $B_H(r)$ without changing the integral:
\[
  J(s) = \int_s^2 \bigl(B_H(z) - B_H(r)\bigr) f(z)\dd < 0,
\]
since $B_H(z) - B_H(r)$ and $f(z)$ have strictly opposite signs on $(s, r)$ and $(r, 2)$. Consequently, if we find $a \in (0, s)$ with $J(a) > 0$, then by the Intermediate Value Theorem there exists $u \in (a, s)$ with $J(u) = 0$; it then remains only to verify $c > \log(2/u)$ and~\eqref{eq:early-simplified} on $(a, s)$.

\subsection{The six small dimensions \texorpdfstring{$3 \le m \le 8$}{3 <= m <= 8}}

For each $m \in \{3, 4, 5, 6, 7, 8\}$, choose the rational endpoints $0 < a < b < 2$ in Table~\ref{tab:small-m} and verify the five inequalities
\begin{equation}\label{eq:small-checks}
  bg(b) < 1, \quad
  I(a) > 0 > I(b), \quad
  J(a) > 0, \quad
  c > \log(2/a), \quad
  c\,I(a) < \bigl(c - \log(2/a)\bigr) D(b).
\end{equation}
The first inequality implies $b < r$ by Lemma~\ref{lem:ideal-g}(c). Since $I$ decreases strictly on $(0, r)$, $I(a) > 0 > I(b)$ implies $a < s < b < r$. Since $J(a) > 0 > J(s)$, there is a root $u \in (a, s)$ of $J(u) = 0$. Finally, for every $u \in (a, s) \subset (a, b)$, monotonicity gives $\log(2/u) < \log(2/a) < c$ (so $k(u) > 0$), $I(u) < I(a)$, and $D(u) > D(b)$, whence
\[
  \frac{c\,I(u)}{c - \log(2/u)} < \frac{c\,I(a)}{c - \log(2/a)} < D(b) < D(u),
\]
proving~\eqref{eq:early-simplified}. Exact rational arithmetic in the companion script \texttt{verify\_scalar.py} (Appendix~\ref{app:certificate}) verifies all five inequalities in~\eqref{eq:small-checks}.

\begin{table}[ht]
\centering
\caption{Rational brackets $(a, b)$ used to certify~\eqref{eq:small-checks} for $3 \le m \le 8$.}
\label{tab:small-m}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$m$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ \\
\midrule
$a$ & $0.2$ & $0.4$ & $0.6$ & $0.8$ & $0.9$ & $1$ \\
$b$ & $0.4$ & $0.65$ & $0.85$ & $1$ & $1.1$ & $1.2$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{All dimensions \texorpdfstring{$m \ge 9$}{m >= 9}}

Display the dependence on $m$ by writing $f_m(z) = 1/z - g_m(z)$. Take $a = 1$. By Lemma~\ref{lem:ideal-g}(a), $P_m(z)$ decreases in $m$, so $f_m(z) \ge f_9(z)$ for all $m \ge 9$ and $z \in (0, 2]$. Exact rational integration (verified in \texttt{verify\_scalar.py}) gives
\begin{equation}\label{eq:m9-int}
  \int_1^2 (z - 1)z^2 f_9(z)\dd = \frac{1922563}{43391094768} > 0.
\end{equation}
Because $(z - 1)z^2 > 0$ on $(1, 2)$, positivity of~\eqref{eq:m9-int} forces $f_9$ to take positive values on $(1, 2)$, so its unique zero $r_9$ satisfies $1 < r_9 < 2$; in particular, $f_9$ changes sign exactly once on $[1, 2]$, from $+$ on $[1, r_9)$ to $-$ on $(r_9, 2)$.

We claim that for any positive function $\psi$ on $(1, 2]$ such that the ratio $q(z) := \psi(z)/[(z - 1)z^2]$ is nonincreasing on $(1, 2]$, we have
\begin{equation}\label{eq:ratio-trick}
  \int_1^2 \psi(z) f_m(z)\dd \ge \int_1^2 \psi(z) f_9(z)\dd \ge q(r_9)\int_1^2 (z - 1)z^2 f_9(z)\dd > 0.
\end{equation}
Indeed, the first inequality holds because $\psi > 0$ and $f_m \ge f_9$; the second holds because $(q(z) - q(r_9))f_9(z) \ge 0$ on all of $(1, 2]$; and the last follows from $q(r_9) > 0$ and~\eqref{eq:m9-int}.

We apply~\eqref{eq:ratio-trick} to two choices of $\psi$:
\begin{enumerate}
  \item $\psi(z) = 1$: clearly $1/[(z-1)z^2]$ decreases strictly on $(1, 2]$, giving $I_m(1) = \int_1^2 f_m > 0$ and hence $1 < s_m < r_m$.
  \item $\psi(z) = B_H(z) - \overline{B}_1$: because $B_H(z) = (1 + z/(m-1))^{m-1}$ is strictly increasing on $[0, 2]$, its weighted average $\overline{B}_1$ on $[0, 1]$ satisfies $\overline{B}_1 < B_H(1)$, so $\psi(z) \ge \psi(1) > 0$ on $[1, 2]$. To see that $q(z) = \psi(z)/\phi(z)$ decreases on $(1, 2]$, where $\phi(z) = z^3 - z^2$, observe that on $(1, 2)$,
  \[
    \bigl(\log B_H'(z)\bigr)' = \frac{m - 2}{m - 1 + z} < 1 < \frac{6z - 2}{3z^2 - 2z} = \bigl(\log \phi'(z)\bigr)',
  \]
  where the second inequality holds because $3z^2 - 8z + 2 \le \max(-3, -2) = -2 < 0$ on $[1, 2]$. Thus $\psi'(t)/\phi'(t) = B_H'(t)/\phi'(t)$ decreases strictly on $[1, 2]$. Since $\psi(1) > 0$, $\phi(1) = 0$, and $\phi' > 0$ on $(1, 2]$, we obtain for every $z \in (1, 2]$:
  \[
    \psi(z) = \psi(1) + \int_1^z \frac{\psi'(t)}{\phi'(t)} \phi'(t)\,dt
    > \frac{\psi'(z)}{\phi'(z)}\int_1^z \phi'(t)\,dt
    = \frac{\psi'(z)}{\phi'(z)} \phi(z),
  \]
  whence $q'(z) = (\psi'\phi - \psi\phi')/\phi^2 < 0$ on $(1, 2]$. Thus~\eqref{eq:ratio-trick} yields $J_m(1) > 0$.
\end{enumerate}

By continuity, there exists $u \in (1, s_m)$ with $J_m(u) = 0$. It remains to check $c > \log(2/u)$ and~\eqref{eq:early-simplified} for $u \in (1, 2)$. First, $\log(2/u) < \log 2 < 1 < 2 < c$, so $k(u) > 0$. Second, on $[1, 2]$ the function $z \exp(2-z)$ decreases to $2$, so by Lemma~\ref{lem:ideal-g}(a), $P_m(z) \ge \exp(2-z) \ge 2/z$. Direct algebra gives the identity
\[
  D(z) - f_m(z) = \frac{2 - z}{4}\left(P_m(z) - \frac{2}{z}\right) \ge 0 \qquad (1 \le z \le 2).
\]
Since $D$ is convex on $[u, 2]$ with $D(2) = 0$, its graph lies below the chord from $(u, D(u))$ to $(2, 0)$, giving
\[
  I_m(u) = \int_u^2 f_m(z)\dd \le \int_u^2 D(z)\dd \le \frac{2 - u}{2} D(u).
\]
Because $u > 1$ and $c > 2$, we have $2\log(2/u) < 2\log 2 < 2 < cu$, which rearranges to $c(2 - u)/2 < c - \log(2/u)$. Multiplying by $D(u)/(c - \log(2/u))$ establishes~\eqref{eq:early-simplified}.

\subsection{Completion of the proof of \texorpdfstring{\eqref{eq:Em-exact}}{Theorem 1.1 for m >= 3}}

Proposition~\ref{prop:two-moments} now gives $E_m \le m/((m - 1)A_m - 1)$ for every $m \ge 3$. For the reverse inequality, the two-point law of~\cite[Theorem~6.3]{CS26} assigns mass $A_m/(1 + A_m)$ at $h = 0$ and mass $1/(1 + A_m)$ at $h = H$. For every allowed weight $G$,
\[
  \frac{A_m}{1 + A_m} R^G(0, 2) + \frac{1}{1 + A_m} R^G(H, 2)
  = \frac{A_m}{1 + A_m}\left(-\frac{G(2)}{2}\right) + \frac{1}{1 + A_m}\left(\frac{A_m G(2)}{2}\right) = 0,
\]
so every test $L$ has nonpositive mean under this law, while $\E h = H/(1 + A_m)$ solves $w/(1 + w) = \E h$ with $w = m/((m - 1)A_m - 1)$. This proves equality in~\eqref{eq:Em-exact}.

Finally, since $c = \int_0^2 g_m$ decreases strictly in $m$ toward $(1 + \exp(2))/4$ by Lemma~\ref{lem:ideal-g}(a), the quotient $E_m = \frac{1/4}{c - 1/4}$ increases strictly in $m$ toward $\exp(-2)$. Evaluating~\eqref{eq:Em-exact} at $m = 3, 4, 5$ yields $E_3 = 3/31$, $E_4 = 81/761$, and $E_5 = 80/713$, giving the stated bounds on $b_4, b_5, b_6$.

\section{A linear initial weight in dimension three}\label{sec:d3-upper}

We now set $m = 2$ (so $H = 2$, $C_h(z) = (1 + hz/2)^2$, $B_h(z) = (1 + hz/2)_+$) and prove the upper bound in~\eqref{eq:E2-bracket}. All terminating decimals below represent exact rational numbers. Define the linear initial profile $P(z) = C + Mz$ on $[0, u)$ and $G_u(z) = 1/z$ on $[u, 2]$, with
\[
  C = 0.873821, \quad
  M = 0.15599, \quad
  u = 0.07277893, \quad
  c = 3.3860558, \quad
  e = 0.25064183.
\]
Since $C, M > 0$, $zP(z) = Cz + Mz^2$ is nonnegative and strictly increasing on $[0, u]$, and $u(C + Mu) < 1$. We verify assumptions~(i) and~(ii) of Lemma~\ref{lem:jump}.

\subsection{Before the jump (\texorpdfstring{$0 < t < u$}{0 < t < u})}

For $0 < t < u$ and admissible $h$, set $p = ht \ge -2$. Direct expansion of~\eqref{eq:RG} yields
\begin{equation}\label{eq:d3-early}
  t\bigl(R^{G_u}(h, t) - ch + e\bigr) = a(t) p^3 + b(t) p^2 + j(t) p + l(t),
\end{equation}
where
\begin{align*}
  a(t) &= \frac{C}{8} + \frac{Mt}{6}, &
  b(t) &= \frac{3C}{4} + Mt\left(1 - \frac{t}{12}\right), \\
  j(t) &= 2C - c + Mt\left(2 - \frac{t}{2}\right), &
  l(t) &= (C + Mt)(1 - t) + et.
\end{align*}
At fixed $p \in \R$, the right-hand side of~\eqref{eq:d3-early} is a quadratic polynomial in $t$ whose $t^2$ coefficient is
\[
  -M\left(1 + \frac{p}{2} + \frac{p^2}{12}\right) < 0,
\]
because $1 + p/2 + p^2/12$ has discriminant $1/4 - 1/3 = -1/12 < 0$. By concavity in $t$, the minimum over $t \in [0, u]$ at each fixed $p \ge -2$ is attained at $t = 0$ or $t = u$.

At both endpoints $t \in \{0, u\}$, exact rational arithmetic (\texttt{verify\_scalar.py}) confirms
\[
  j(t) < 0, \qquad b(t) > 2a(t) > 0, \qquad l(t) > 0.
\]
For $p \in [-2, 0]$, this gives $a p^3 + b p^2 + j p + l = p^2(b + ap) + jp + l > 0$ term by term. For $p \ge 0$, we certify positivity of a cubic $ap^3 + bp^2 + jp + l$ with $a > 0$ by choosing a rational anchor $q > 0$ and subtracting $ap(p - q)^2 \ge 0$, leaving the quadratic
\[
  (b + 2aq)p^2 + (j - aq^2)p + l.
\]
With $q = 1$ at $t = 0$ and $q = 0.97462$ at $t = u$, both quadratics have positive leading coefficient $b + 2aq > 0$ and strictly negative discriminant $(j - aq^2)^2 - 4(b + 2aq)l < 0$, proving $R^{G_u}(h, t) > ch - e$ for all admissible pairs with $0 < t < u$.

\subsection{The terminal endpoint \texorpdfstring{$t = 2$ ($h \ge -1$)}{t = 2 (h >= -1)}}

Introduce the two tail moments
\[
  L := \int_0^2 G_u(z)\dd = Cu + \frac{Mu^2}{2} + \log\frac{2}{u},
  \qquad
  B := 1 - \frac{1}{2}\int_0^2 zG_u(z)\dd = \frac{u}{2} - \frac{Cu^2}{4} - \frac{Mu^3}{6}.
\]
The rational logarithm enclosure in \texttt{verify\_scalar.py} certifies
\begin{equation}\label{eq:LB-bounds}
  \begin{aligned}
    3.377484848 &=: L_- < L < L_+ := 3.377484849, \\
    0.035222335 &=: B_- < B < B_+ := 0.035222336.
  \end{aligned}
\end{equation}
For $h \ge -1$, we have $\T = 2$ and $G_u(2) = 1/2$, and expanding~\eqref{eq:RG} gives
\begin{equation}\label{eq:d3-t2}
  R^{G_u}(h, 2) - ch + e
  = \left(e - \frac{1}{4}\right) + (L - c)h + \left(\frac{7}{4} - B - \frac{L}{2}\right)h^2 + \frac{B}{2} h^3.
\end{equation}
Since $e > 1/4$, $L < L_+ < c$, and $\frac{7}{4} - B - \frac{L}{2} > \frac{7}{4} - B_+ - \frac{L_+}{2} > \frac{B_+}{2} > \frac{B}{2} > 0$, the right-hand side of~\eqref{eq:d3-t2} is strictly positive on $[-1, 0]$. For $h \ge 0$, replacing each coefficient by its lower bound from~\eqref{eq:LB-bounds} yields a cubic with coefficients $B_-/2$, $\frac{7}{4} - B_+ - \frac{L_+}{2}$, $L_- - c$, and $e - 1/4$, which is certified strictly positive on $[0, \infty)$ by the same quadratic-discriminant test with anchor $q = 0.14366$.

\subsection{The focal endpoint \texorpdfstring{$t = 2/v$ ($h = -v < -1$, $v \le 2/u$)}{t = 2/v (h = -v < -1)}}

For $h = -v < -1$ with $\T = 2/v \ge u$, note that $1 \le v \le 2/u < 27.5$. At $t = 2/v$, the endpoint factor $C_{-v}(2/v)$ vanishes, and removing the reciprocal tail $[2/v, 2]$ from the moments $L$ and $B$ gives
\[
  \int_0^{2/v}\left(1 - \frac{vz}{2}\right) G_u(z)\dd
  = \bigl(L - \log v\bigr) - \frac{v}{2}\Bigl(2(1 - B) - (2 - 2/v)\Bigr)
  = L - 1 - \log v + Bv.
\]
Hence $R^{G_u}(-v, 2/v) = -v(1 + v/2)(L - 1 - \log v + Bv)$, so the inequality $R^{G_u}(-v, 2/v) \ge -cv - e$ is equivalent to $(1 + v/2)(L - 1 - \log v + Bv) - e/v \le c$. Using $L < L_+$ and $B < B_+$, it suffices to prove $F(v) < c$ on $[1, 27.5]$, where
\[
  F(v) := \left(1 + \frac{v}{2}\right)(L_+ - 1 - \log v + B_+ v) - \frac{e}{v}.
\]
Differentiating twice gives
\begin{align*}
  F'(v) &= \frac{1}{2}(L_+ - 1 - \log v + B_+ v) + \left(1 + \frac{v}{2}\right)\left(B_+ - \frac{1}{v}\right) + \frac{e}{v^2}, \\
  v^3 F''(v) &= B_+ v^3 - \frac{1}{2}v^2 + v - 2e.
\end{align*}
Set $x = 2.3323$ and $y = 2.3324$. Exact evaluation shows that the cubic $v^3 F''(v)$ has signs $-, +, -, +$ at $0, 1, 2, 27.5$ and is negative at $y$. Because a cubic has at most three real roots, $v^3 F''(v)$ has one root in $(0, 1)$, one root $r_2 \in (1, 2)$, and one root $r_3 \in (y, 27.5)$. Therefore $F'$ increases on $[1, r_2]$, decreases on $[r_2, r_3]$ (which contains $[x, y]$), and increases on $[r_3, 27.5]$. Exact rational enclosures verify
\[
  F'(1) > 0, \qquad F'(x) > 0, \qquad F'(y) < 0, \qquad F'(27.5) < 0.
\]
Thus $F' > 0$ on $[1, x]$, $F'$ vanishes once in $(x, y)$, and $F' < 0$ on $[y, 27.5]$. Consequently $F$ attains its global maximum on $[1, 27.5]$ at a unique point $v_* \in (x, y)$. Since $F'' < 0$ on $[x, y]$, concavity gives
\[
  \max_{v \in [1, 27.5]} F(v) = F(v_*) \le F(x) + (y - x) F'(x) < c,
\]
verified in \texttt{verify\_scalar.py}. Lemma~\ref{lem:jump} therefore yields
\[
  E_2 \le \frac{e}{c - e} = \frac{25064183}{313541397} < 0.079939,
  \qquad
  b_3 \ge 1 - E_2 \ge \frac{288477214}{313541397} > 0.920061.
\]

\section{A dual law for the lower bound on \texorpdfstring{$E_2$}{E2}}\label{sec:obstruction}

We now prove the lower bound $E_2 > 0.07993895052$ in~\eqref{eq:E2-bracket}, showing that our upper bound in Section~\ref{sec:d3-upper} is within $4.1 \times 10^{-8}$ of the value of $E_2$. We construct an explicit finite positive Borel measure $\mu$ on admissible pairs $(h, t)$ (for $m = 2$) with finite first moment in $h$, such that $\int R^G(h, t)\,d\mu(h, t) \le 0$ for every allowed weight $G$, and then normalize and project $\mu$ onto the $h$-coordinate.

\subsection{Choice of the two atoms}

Set the exact rational parameters
\[
  a = 0.14366134, \qquad v = 2.33236, \qquad u = 0.07278418,
\]
and define
\[
  p = a\left(1 - \frac{a}{2}\right), \qquad
  q = v\left(1 + \frac{v}{2}\right), \qquad
  r = \frac{p(1 + au/2)}{q(1 - vu/2)}, \qquad
  \ell = \frac{pa + rqv}{2}.
\]
Note that $0 < u < 1/10 < 2/v < 2$ and $p, q, r, \ell > 0$. Start with point masses $1$ at the admissible pair $(a, 2)$ and $r$ at the focal admissible pair $(-v, 2/v)$. For any allowed weight $G$, since $C_{-v}(2/v) = 0$, the sum of~\eqref{eq:RG} at these two atoms is
\begin{align*}
  R^G(a, 2) + r R^G(-v, 2/v)
  &= (1 + a)^2\left(a - \frac{1}{2}\right) G(2)
     + p\int_0^2 \left(1 + \frac{az}{2}\right) G(z)\dd \\
  &\quad - rq\int_0^{2/v} \left(1 - \frac{vz}{2}\right) G(z)\dd.
\end{align*}
The choice of $r$ enforces $rq - p = \ell u$, so on $[0, 2/v]$ the combined integral kernel multiplying $G(z)$ simplifies identically to
\[
  p\left(1 + \frac{az}{2}\right) - rq\left(1 - \frac{vz}{2}\right)
  = (p - rq) + \frac{pa + rqv}{2} z
  = \ell(z - u).
\]
On $(2/v, 2]$, only the first atom contributes, with positive kernel $p(1 + az/2) > 0$. Thus the kernel multiplying $G(z)$ is strictly negative on $[0, u)$ and nonnegative on $[u, 2]$.

On $[u, 2]$, monotonicity of $zG(z)$ implies $G(z) \le 2G(2)/z$. Replacing $G(z)$ by $2G(2)/z$ on $[u, 2]$ therefore gives an upper bound for the endpoint term plus the $[u, 2]$ integral:
\[
  R^G(a, 2) + r R^G(-v, 2/v)
  \le 2G(2)\,\Gamma_{\mathrm{tail}} - \ell\int_0^u (u - z) G(z)\dd,
\]
where
\[
  \Gamma_{\mathrm{tail}}
  := \frac{(1 + a)^2(a - 1/2)}{2}
     + p\left(\log\frac{2}{u} + a\left(1 - \frac{u}{2}\right)\right)
     - rq\left(\log\frac{2}{uv} - 1 + \frac{uv}{2}\right).
\]
Exact arithmetic in \texttt{verify\_scalar.py} certifies $\Gamma_{\mathrm{tail}} < 0$, so $2G(2)\Gamma_{\mathrm{tail}} \le 0$ for every allowed weight $G \ge 0$.

\subsection{Cancelling the deficit below \texorpdfstring{$u$}{u} via a Volterra integral equation}

To cancel the remaining negative deficit $-\ell\int_0^u (u - z)G(z)\dd$ simultaneously for every allowed weight $G$, we add a continuous measure $w(t)\,dt$ supported on the early-contact curve $(h, t) = (1/t, t)$ for $0 < t < u$. Each point $(1/t, t)$ is admissible (since $ht = 1 \ge -2$), and~\eqref{eq:RG} evaluates there to
\[
  R^G(1/t, t) = A(t) G(t) - \int_0^t K(t, z) G(z)\dd,
\]
where, for $0 < z < t < u < 1/10$,
\[
  A(t) := \frac{9}{4}\left(\frac{2}{t} - 1\right) > 0,
  \qquad
  K(t, z) := \frac{1}{t}\left(\frac{1}{2t} - 1\right)\left(1 + \frac{z}{2t}\right) > 0.
\]

\begin{lemma}[Existence, integrability, and exact Fubini cancellation]\label{lem:volterra}
Define the positive linear integral operator $T$ on $L^1(0, u)$ by
\[
  (Ty)(z) := \int_z^u \frac{K(t, z)}{A(t)}\,y(t)\,dt \qquad (0 < z < u).
\]
Then $\|T\|_{L^1(0, u) \to L^1(0, u)} \le 5/36 < 1$. Setting $y_0(z) := \ell(u - z)$, the Neumann series $y := \sum_{n=0}^\infty T^n y_0$ converges in $L^1(0, u)$ to a nonnegative function $y \in L^1(0, u)$ solving $y = y_0 + Ty$. Putting $w(t) := y(t)/A(t) \ge 0$, we have:
\begin{enumerate}
  \item[\textup{(a)}] $\displaystyle\int_0^u \left(1 + \frac{1}{t}\right) w(t)\,dt < \infty$, and
  \item[\textup{(b)}] for every bounded measurable function $G$ on $[0, u]$, the function $t \mapsto w(t) R^G(1/t, t)$ lies in $L^1(0, u)$ and satisfies
  \begin{equation}\label{eq:fubini-cancel}
    \int_0^u w(t) R^G(1/t, t)\,dt = \ell \int_0^u (u - z) G(z)\dd.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For any $t \in (0, u)$, direct integration gives
\[
  \int_0^t K(t, z)\dd
  = \frac{1}{t}\left(\frac{1}{2t} - 1\right)\left(t + \frac{t}{4}\right)
  = \frac{5}{4}\left(\frac{1}{2t} - 1\right).
\]
Dividing by $A(t) = \frac{9}{4}(2/t - 1)$ yields
\[
  \frac{1}{A(t)}\int_0^t K(t, z)\dd
  = \frac{5(1/2 - t)}{9(2 - t)}
  < \frac{5}{36} \qquad (0 < t < u),
\]
since $(1/2 - t)/(2 - t)$ decreases strictly on $[0, 1/2]$. By Tonelli's theorem, for every $f \in L^1(0, u)$,
\[
  \|Tf\|_{L^1(0, u)}
  \le \int_0^u |f(t)| \left(\frac{1}{A(t)}\int_0^t K(t, z)\dd\right) dt
  \le \frac{5}{36}\|f\|_{L^1(0, u)},
\]
so $\|T\|_{L^1 \to L^1} \le 5/36 < 1$. Since $y_0 \in L^1(0, u)$ is nonnegative and $T$ preserves nonnegativity, the Neumann series $y = \sum_{n=0}^\infty T^n y_0$ converges in $L^1(0, u)$ (and monotonically pointwise a.e.) to a nonnegative solution $y \in L^1(0, u)$ of $y - Ty = y_0$.

For~(a), note that on $(0, u) \subset (0, 1/10)$,
\[
  \frac{w(t)}{t} = \frac{y(t)}{t A(t)} = \frac{4}{9(2 - t)} y(t) \le \frac{4}{9(2 - u)} y(t),
\]
and $w(t) \le u\,w(t)/t$, so both $w$ and $w(t)/t$ lie in $L^1(0, u)$.

For~(b), let $G \in L^\infty(0, u)$. Then
\[
  \int_0^u w(t) A(t) |G(t)|\,dt \le \|G\|_\infty \|y\|_{L^1(0, u)} < \infty
\]
and
\begin{align*}
  \int_0^u \int_0^t w(t) K(t, z) |G(z)|\dd\,dt
  &\le \|G\|_\infty \int_0^u y(t)\left(\frac{1}{A(t)}\int_0^t K(t, z)\dd\right) dt \\
  &\le \frac{5}{36}\|G\|_\infty \|y\|_{L^1(0, u)} < \infty.
\end{align*}
Hence $t \mapsto w(t) R^G(1/t, t)$ is integrable on $(0, u)$, and Fubini's theorem justifies interchanging the integrals:
\begin{align*}
  \int_0^u w(t) R^G(1/t, t)\,dt
  &= \int_0^u y(z) G(z)\dd - \int_0^u (Ty)(z) G(z)\dd \\
  &= \int_0^u y_0(z) G(z)\dd
   = \ell\int_0^u (u - z) G(z)\dd. \qedhere
\end{align*}
\end{proof}

\subsection{Completing the lower bound on \texorpdfstring{$E_2$}{E2}}

Set $Z := 1 + r + \int_0^u w(t)\,dt \in (0, \infty)$, and define the Borel probability measure $\nu$ on $\R$ by
\[
  \int_\R \varphi(h)\,d\nu(h)
  := \frac{1}{Z}\left(\varphi(a) + r\,\varphi(-v) + \int_0^u \varphi(1/t)\,w(t)\,dt\right).
\]
By Lemma~\ref{lem:volterra}(a), $\nu$ has finite first moment. For every test $L$ with associated allowed weight $G$ (which is Lipschitz on $[0, 2]$, hence bounded on $[0, u]$), we have $L(h) \le R^G(h, t)$ at every admissible pair, so combining the two-atom bound with~\eqref{eq:fubini-cancel} yields
\[
  Z\int_\R L(h)\,d\nu(h)
  \le R^G(a, 2) + r R^G(-v, 2/v) + \int_0^u w(t) R^G(1/t, t)\,dt
  \le 2G(2)\,\Gamma_{\mathrm{tail}} \le 0.
\]
Thus $\int_\R L\,d\nu \le 0$ for every test $L$.

To compute a lower bound for the mean, put
\[
  Y_j=\int_0^u t^{j-1}w(t)\,dt,\qquad
  k_j=\frac1{j+1}+\frac1{2(j+2)}\qquad(j\ge0).
\]
In particular $Z=1+r+Y_1$, and the continuous component contributes $Y_0/Z$ to the mean. Taking $G(z)=z^j$ in~\eqref{eq:fubini-cancel} gives
\begin{equation}\label{eq:moment-recursion}
 \left(\frac92-\frac{k_j}2\right)Y_j-
 \left(\frac94-k_j\right)Y_{j+1}
 =\frac{\ell u^{j+2}}{(j+1)(j+2)} .
\end{equation}
Indeed, $\int_0^t K(t,z)z^j\dd=k_jt^{j-1}(1/2-t)$, while
$A(t)t^j=(9/4)t^{j-1}(2-t)$.

Set $y_6=0$ and compute $y_5,\ldots,y_0$ by the same recurrence. Since $0<k_j\le5/4$, solving for $Y_j$ gives an increasing affine function of $Y_{j+1}$. Hence $y_j\le Y_j$ by backward induction. To bound the normalized mean we must account for the dependence of the numerator and denominator on this tail. Put
\[
  E=0.07993895052,\qquad x=E/(1+E).
\]
At $j=0$ the recurrence gives $Y_0-y_0=(8/31)(Y_1-y_1)$. Since $x<8/31$, it follows that
\begin{align*}
 Z\left(\int_\R h\,d\nu(h)-x\right)
 &=a-rv-(1+r)x+Y_0-xY_1\\
 &\ge a-rv-(1+r)x+y_0-xy_1>0 .
\end{align*}
The last comparison uses only rational arithmetic and is verified in Appendix~\ref{app:certificate}. By continuity of $w\mapsto w/(1+w)$, the same law admits some $w>E$ in Definition~\ref{def:Em}. This proves $E_2>E$ and completes the proof of Theorem~\ref{thm:main}.

\section{Rigorous comparison with Badger-Jain}\label{sec:bj}

Throughout this section we use the notation of~\cite[Sections~6, 7, and~9]{BJ26}. Set $N=d-1\ge2$, $\beta=1-1/N=1/H$, $\lambda=1+1/N$ and
\[
 P_N(r,k)=(1+rk/N)_+^N,\qquad P_N^-(r,k)=(1+rk/N)_+^{N-1}.
\]
Thus $k=h$, $r=z$, $P_N(r,k)=C_h(z)$ on $[0,T(k)]$, and $P_N^-(r,k)=B_h(z)$.

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:bj-comparison}(a)}{Theorem 1.2(a)}: inclusion of scalar test cones}

Recall from~\cite[Section~6.1 and Theorem~6.1]{BJ26} that a \emph{regular cap} $C : [0, \infty) \to [1, \infty)$ is bounded, piecewise smooth with finitely many pieces, and equal to $1$ on $(2, \infty)$, with $d(r) := 1 + r(C(r) - 1) \ge 1$ and $F$ solving $F'/F = (1 - 2C)/d$ with $F(0) = 1$. Its scalar kernel is
\[
  J_{C, N}(k) = \int_0^2 \left(1 - \frac{r}{2}\right)\frac{F(r)}{d(r)}\bigl(C(r) - k\bigr)_+ P_N(r, k)\,dr,
\]
and the scalar test reads $\int J_{C, N}\,d\pi \ge 1/2$, i.e.\ $\int (1 - 2J_{C, N})\,d\pi \le 0$.

Similarly, recall from~\cite[Lemma~7.1]{BJ26} that an \emph{admissible singular weight} is a positive $C^1$, piecewise-smooth function $f$ on $[0, 2]$, smooth near $0$, with $g_f(r) := f(r) + rf'(r) > 0$ on $[0, 2)$, $f'(2) = -f(2)/2$, cap
\begin{equation}\label{eq:bj-cap}
  C(r) = \frac{1}{r} - \frac{(2 - r)f'(r)}{f(r) + rf'(r)} \ge 1 \qquad (0 < r < 2),
\end{equation}
and $A(r) := C(r) - 1/r$ extending continuously and piecewise smoothly to $[0, 2]$. Its renormalized kernel is
\begin{align*}
  T_{f, N}(k) &= \frac{1 - 2k}{2} f(2) P_N(2, k) - k(1 - \beta k)\int_0^2 f(r) P_N^-(r, k)\,dr, \\
  \Psi_{f, N}(k) &= T_{f, N}(k) + \int_0^2 \frac{f(r) + rf'(r)}{r}\bigl(k - C(r)\bigr)_+ P_N(r, k)\,dr,
\end{align*}
and the singular test reads $\int \Psi_{f, N}\,d\pi \ge 0$, i.e.\ $\int (-\Psi_{f, N})\,d\pi \le 0$.

The link between the two frameworks rests on the following differentiation identity for $R^G(k, r)$ (written in~\eqref{eq:RG} with $m = N$). For any Lipschitz, piecewise-$C^1$ weight $G$ on $[0, 2]$ and any $r \in (0, T(k))$ where $G'$ exists, differentiating~\eqref{eq:RG} using $\partial_r P_N(r, k) = k P_N^-(r, k)$ and $P_N = (1 + rk/N)P_N^-$ yields
\begin{equation}\label{eq:RG-deriv-general}
  \partial_r R^G(k, r)
  = \frac{P_N(r, k)}{r}\Bigl[\bigl(G(r) + rG'(r)\bigr)\left(k - \frac{1}{r}\right) + (2 - r)G'(r)\Bigr].
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:bj-comparison}(a)]
\emph{Regular caps.} Let $C \ge 1$ be a regular cap with associated $d, F$, and set $G(r) := rF(r)$ on $[0, 2]$. Since $C$ is bounded and piecewise smooth, $G \ge 0$ is Lipschitz and piecewise $C^1$ on $[0, 2]$. Moreover,
\[
  \bigl(rG(r)\bigr)' = \bigl(r^2 F(r)\bigr)' = rF(r)\left(2 + r\frac{1 - 2C}{1 - r + rC}\right) = \frac{r(2 - r)F(r)}{d(r)} \ge 0,
\]
so $rG(r)$ is nondecreasing on $[0, 2]$ and $G$ is an allowed weight. Similarly, $G'(r) = F(r)(1 - rC(r))/d(r)$, so substituting $G + rG' = r(2 - r)F/d$ and $G' = (1 - rC)F/d$ into~\eqref{eq:RG-deriv-general} yields
\begin{equation}\label{eq:RG-deriv-cap}
  \partial_r R^G(k, r) = \frac{(2 - r)F(r)}{d(r)}\bigl(k - C(r)\bigr) P_N(r, k).
\end{equation}
Since $G(r)=rF(r)$ with $F(0)=1$, we have $\lim_{r\downarrow0}R^G(k,r)=1$. Integrating~\eqref{eq:RG-deriv-cap} up to $T(k)$ and using $P_N(r,k)=0$ for $T(k)<r\le2$ gives
\[
  1-R^G(k,T(k))=\int_0^{T(k)}
  \frac{(2-r)F(r)}{d(r)}(C(r)-k)P_N(r,k)\,dr .
\]
Replacing $C(r)-k$ by its positive part on the right gives $2J_{C,N}(k)$. The difference is the integral of the positive part of~\eqref{eq:RG-deriv-cap}, so
\[
  1 - 2J_{C, N}(k)
  = R^G(k, T(k)) - \int_0^{T(k)} \bigl(\partial_r R^G(k, r)\bigr)_+\,dr.
\]
Hence, for every admissible pair $(k, t)$,
\begin{align*}
  R^G(k, t)
  &= R^G(k, T(k)) - \int_t^{T(k)} \partial_r R^G(k, r)\,dr \\
  &\ge R^G(k, T(k)) - \int_0^{T(k)} \bigl(\partial_r R^G(k, r)\bigr)_+\,dr
   = 1 - 2J_{C, N}(k).
\end{align*}
Furthermore, $L(k) := 1 - 2J_{C, N}(k)$ is continuous and in fact bounded on $\R$: for $k > \|C\|_\infty$ we have $J_{C, N}(k) = 0$, while for $k < -N/2$ we have $T(k) = N/|k|$ and $0 \le 2J_{C, N}(k) \le \int_0^{N/|k|} 2(\|C\|_\infty + |k|)\,dr = O(1)$. The uniform cutoff bound $R^{G\chi_\epsilon}(k, t) \ge -K(1 + |k|)$ follows verbatim from the last paragraph of the proof of Lemma~\ref{lem:jump} (using $R^G(k, t) \ge L(k)$ for $k \notin (0, H)$ and boundedness of $G$ for $0 < k < H$). Thus $1 - 2J_{C, N}$ is a Colbrook--Sadeghi test.

\emph{Singular renormalized weights.} Let $f$ be an admissible singular weight in~\cite[Lemma~7.1]{BJ26}. Then $f$ is nonnegative, Lipschitz, and piecewise $C^1$ on $[0, 2]$ with $(rf)'=f+rf'>0$ on $[0,2)$ and $(rf)'(2)=0$, so $G = f$ is an allowed weight. Solving~\eqref{eq:bj-cap} for $(2 - r)f' = (f + rf')(1/r - C(r))$ and substituting into~\eqref{eq:RG-deriv-general} gives
\[
  \partial_r R^f(k, r) = \frac{f(r) + rf'(r)}{r}\bigl(k - C(r)\bigr) P_N(r, k).
\]
Since $R^f(k, T(k)) = -T_{f, N}(k)$ directly from the definitions (both at $T(k) = 2$ and at $T(k) < 2$), we obtain
\[
  -\Psi_{f, N}(k)
  = R^f(k, T(k)) - \int_0^{T(k)} \bigl(\partial_r R^f(k, r)\bigr)_+\,dr
  \le R^f(k, t)
\]
for every admissible pair $(k, t)$. By~\cite[Lemma~7.1(i), (iv)]{BJ26}, $-\Psi_{f, N}$ is continuous (locally absolutely continuous) with at most linear growth, and the same cutoff argument shows $R^{f\chi_\epsilon}(k, t) \ge -K(1 + |k|)$. Hence $-\Psi_{f, N}$ is a Colbrook--Sadeghi test.

Consequently, every probability law $\nu$ admissible in Definition~\ref{def:Em} automatically satisfies all Badger--Jain dimension-$N$ scalar tests, yielding $E_N \le E_N^{\mathrm{BJ}}$ for every $N \ge 2$ and $E_2^{\mathrm{BJ}} \ge E_2 > 0.07993895052$.
\end{proof}

\begin{remark}
If $C$ is nonincreasing on $(0,2)$, the derivative $\partial_rR^f(k,r)$ changes sign at most once, from negative to positive. In that case $-\Psi_{f,N}(k)=\inf_{0<t\le T(k)}R^f(k,t)$. In general, the cap condition~\eqref{eq:bj-cap} implies $rf'(r)\le(1-r)f(r)$, so in particular $f'\le0$ on $[1,2]$. These restrictions suggest a possible difference in the two optima. The inclusion proved above leaves open whether $E_2<E_2^{\mathrm{BJ}}$.
\end{remark}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:bj-comparison}(b)-(c)}{Theorem 1.2(b)-(c)}}

In~\cite[Section~9]{BJ26}, Badger and Jain normalize an admissible weight by $f(2) = 1$, put $s = \int_0^2 f(r)\,dr$, and define $W(r) = \int_0^r u L_N f(u)\,du$, where $L_N f = [(N-1+r)f'' + (N+2)f']/(N+1)$. They call $f$ \emph{balanced} if $s = \beta f(0)$ (equivalently $W(2) = 0$). Whenever $f$ is balanced with $W \ge 0$, $W \not\equiv 0$, $2\beta f(0)>1$, and clipping is controlled as in~\cite[Lemma~9.1]{BJ26}, they obtain the upper bound
\begin{equation}\label{eq:bj-92}
  w_{N+1} < \frac{1}{2\beta f(0) - 1}.
\end{equation}
Their first construction (\cite[Corollary~9.2]{BJ26}) uses the constant-offset family
\[
  F_M(r) = \left(\frac{2M}{2 + (M - 1)r}\right)^{M/(M - 1)}, \qquad M > 1,
\]
with $M = q_N > 2$ uniquely solving $q_N^{1/(q_N - 1)} = 2N/(N+1)$, giving $w_{N+1} < \frac{N+1}{4(N-1)q_N - (N+1)}$.

Their refinement (\cite[Theorem~9.3]{BJ26}) takes $M > q_N$, lets $t = t(M) \in (0, 2)$ be the unique interior solution of $\int_t^2 r L_N F_M(r)\,dr=0$, and defines the joined weight $f_{N, M}$ to equal $F_M$ on $[t, 2]$ and to solve the homogeneous equation $L_N f = 0$ on $[0, t]$ with matching value and derivative at $t$:
\begin{equation}\label{eq:bj-98}
  f_{N, M}(r) = F_M(t) - \frac{(N - 1 + t) F_M'(t)}{N + 1}\left[\left(\frac{N - 1 + t}{N - 1 + r}\right)^{N + 1} - 1\right]
  \qquad (0 \le r \le t).
\end{equation}
At $M=q_N$ set $t=0$. The ideal comparison weight $2g$ of Section~\ref{sec:higher-construct} also solves $L_N f=0$. The two constructions modify this solution in different ways.
\begin{itemize}
  \item Badger and Jain~\cite[Theorem~9.3]{BJ26} glue a solution of $L_N f = 0$ on $[0, t]$ in $C^1$ to $F_M$ on $[t, 2]$ and enforce a \emph{single} balance condition $W(2) = 0$ with $W \ge 0$. By~\cite[(9.3)]{BJ26}, nonnegativity of $W$ makes the affine majorant $\frac{1}{2} - sk$ strictly greater than $T_{f, N}(k)$ at every $k \ne 0$, forcing a strict positive slack at the second distinguished curvature $k = H = 1/\beta$.
  \item In Sections~\ref{sec:higher-construct}--\ref{sec:higher-exist}, the auxiliary weight jumps to $1/z$, the limit of $F_M(z)/2$. The two moment conditions allow the change of weight to have signs $-,+,-$ while keeping the terminal affine minorant tangent at both $0$ and $H$. Lemma~\ref{lem:jump} then permits smoothing with arbitrarily small loss.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:bj-comparison}(b)]
For any $N \ge 2$ and $M \ge q_N$, the joined weight $f = f_{N, M}$ of~\cite[Theorem~9.3]{BJ26} is balanced ($s = \beta f(0)$), satisfies $f(2) = 1$, and has $W = 0$ on $[0, t]$ and $W > 0$ on $(t, 2)$. By~\cite[(9.3)]{BJ26}, for every $k \in \R$,
\[
  \frac{1}{2} - sk - T_{f, N}(k)
  = \int_0^2 \frac{W(r)}{r^2}\bigl[1 + (rk - 1)P_N(r, k)\bigr]\,dr.
\]
Evaluate this identity at $k = H = 1/\beta = N/(N-1)$. Since $s = \beta f(0)$, we have $sH = f(0)$. Moreover, $1 - \beta H = 0$, $f(2) = 1$, $(1 - 2H)/2 = -(N + 1)/(2(N - 1))$, and $P_N(2, H) = ((N + 1)/(N - 1))^N$, so
\[
  T_{f, N}(H) = \frac{1 - 2H}{2} P_N(2, H) = -\frac{1}{2}\left(\frac{N + 1}{N - 1}\right)^{N + 1} = -\frac{A_N}{2}.
\]
Substituting both evaluations into~\cite[(9.3)]{BJ26} gives the exact defect identity~\eqref{eq:bj-defect}:
\[
  \frac{1 + A_N}{2} - f_{N, M}(0)
  = \int_t^2 \frac{W(r)}{r^2}\Bigl[1 + (rH - 1)\bigl(1 + \tfrac{rH}{N}\bigr)^N\Bigr]\,dr.
\]
As a function of $x = rH > 0$, the bracket $1 + (x - 1)(1 + x/N)^N$ vanishes at $x = 0$ and has derivative $\lambda x(1 + x/N)^{N-1} > 0$, so it is strictly positive on $(t, 2)$. Because $W > 0$ on $(t, 2)$, the integral in~\eqref{eq:bj-defect} is strictly positive, proving $f_{N, M}(0) < (1 + A_N)/2$.

As $M \to \infty$, we have $F_M(r) \to 2/r$ locally uniformly with derivatives on $(0, 2]$, and the joining point $t(M)$ converges to the unique $u_\infty \in (0, 2)$ solving
\[
  \int_{u_\infty}^2 r L_N(2/r)\,dr
  = \frac{2}{N + 1}\left[2(N - 1)\left(\frac{1}{u_\infty} - \frac{1}{2}\right) - N\log\frac{2}{u_\infty}\right] = 0.
\]
Indeed, the bracket in the preceding formula is positive near zero, decreases up to $2(N-1)/N$, then increases to zero at two. Its signs on either side of the interior zero persist for large $M$, trapping the unique interior root $t(M)$.
The limiting weight $f_{N, \infty}$ equals $2/r$ on $[u_\infty, 2]$ and is given on $[0, u_\infty]$ by~\eqref{eq:bj-98} with $F_M(t) = 2/u_\infty$ and $F_M'(t) = -2/u_\infty^2$. On $[u_\infty,2]$ its primitive $W_\infty(r) = \int_{u_\infty}^r u L_N(2/u)\,du$ remains strictly positive on $(u_\infty, 2)$ and vanishes at $2$, so passing to the limit in~\eqref{eq:bj-defect} gives
\[
  f_{N, M}(0) < f_{N, \infty}(0) < \frac{1 + A_N}{2}
  \qquad \text{for all } M \ge q_N,
\]
where the first strict inequality is the strict monotonicity of $M \mapsto f_{N, M}(0)$ proved in~\cite[Theorem~9.3]{BJ26}. For $N\ge3$ we have
\[
  \frac{1}{2\beta \cdot \frac{1 + A_N}{2} - 1}
  = \frac{1}{\frac{N-1}{N}(1 + A_N) - 1}
  = \frac{N}{(N - 1)A_N - 1} = E_N
\]
by Theorem~\ref{thm:main}. The denominators in~\eqref{eq:bj-92} are positive already at $M=q_N$, since $\beta f_{N,q_N}(0)=2q_N(N-1)/(N+1)>1/2$. Taking reciprocals therefore gives the asserted strict comparison for $N\ge3$.

When $N=2$ the two-point expression is $1/13$, which is strictly smaller than $E_2$. Here we use the limiting joining point directly. The certificate in Appendix~\ref{app:certificate} gives $0.569336<u_\infty<0.569337$. Substitution in~\eqref{eq:bj-98} yields
\[
 E_2<0.079939<0.085033<
 \frac{1}{f_{2,\infty}(0)-1}<
 \frac{1}{f_{2,M}(0)-1}.
\]
This completes part~\textup{(b)}. For parameters outside the hypotheses of~\cite[Lemma~9.1]{BJ26}, the comparison concerns the value of the expression in~\eqref{eq:bj-92} alone.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bj-comparison}(c)]
Recall that~\cite[(9.9)]{BJ26} defines $M_N$ as the first $M > q_N$ solving $t(M)(M/\lambda - a) = 1$, where $a = 3(N+1)/(2(N-1))$. Because $t(M)(M/\lambda - a) \to 0 < 1$ as $M \downarrow q_N$, any $M_1 > q_N$ satisfying $t(M_1)(M_1/\lambda - a) > 1$ obeys $M_N < M_1$ by the Intermediate Value Theorem, and hence $f_{N, M_N}(0) < f_{N, M_1}(0)$ by monotonicity in $M$. Using the closed-form antiderivative
\[
  (N + 1)\int_t^2 r L_N F_M(r)\,dr
  = \Bigl[r(N - 1 + r)F_M'(r) + \bigl(Nr - N + 1 + N(2 + (M-1)r)\bigr)F_M(r)\Bigr]_t^2,
\]
\texttt{verify\_scalar.py} certifies for $N = 41$ ($d = 42$) and $M_1 = 2.8146 > q_{41}$ that $t(M_1) \in (0.852946, 0.852948)$, $t(M_1)(M_1/\lambda - a) > 1$, and $(2\beta f_{41, M_1}(0) - 1)^{-1} > e^{-2}$.

\paragraph{Monotonicity of the joining point.}
Write $\tau_N(M)=t(M)$ to show its dependence on $N$, and put
\[
 d_M(r)=2+(M-1)r,\qquad I_N(t,M)=\int_t^2 r L_N F_M(r)\,dr .
\]
We also consider $N=\infty$ with $q_\infty=2$ and $L_\infty f=f''+f'$. For $M>q_N$, differentiation gives
\begin{equation}\label{eq:joining-integrand}
 r L_N F_M(r)=
 \frac{r M^2 F_M(r)}{d_M(r)^2}
 \left(\frac{2(N-1)-Nr}{N+1}-\frac{3-r}{M}\right),
\end{equation}
where the first fraction in parentheses is $2-r$ at infinity.
The affine factor decreases strictly in $r$ and is negative at two.
For finite $N$, $I_N(0,M)>0$ by~\cite[(9.6)]{BJ26}.
For $N=\infty$ we have $I_\infty(0,M)=2M-F_M(0)>0$, since
$M^{1/(M-1)}<2$ for $M>2$. Thus the integrand changes sign once from positive to negative on $(0,2)$. The function $I_N(\cdot,M)$ has a unique interior zero $\tau_N(M)$, is positive to its left and negative between this zero and two. The interior zero is simple and depends continuously on $M$.

We claim that $\tau_N(M)$ is strictly increasing for every such $N$.
Take $M_2>M_1>q_N$. The ratio of the positive prefactors in~\eqref{eq:joining-integrand} for $M_2$ and $M_1$ decreases in $r$, because
\[
 \partial_r\partial_M\log\left(\frac{M^2F_M(r)}{d_M(r)^2}\right)
 =-\frac{6-r}{d_M(r)^2}<0.
\]
On $[\tau_N(M_1),2]$, the integrand for $M_1$ has integral zero. Multiplying it by the decreasing ratio makes the integral positive, as is seen by subtracting the value of the ratio at the sign change. Replacing the affine factor by that for $M_2$ increases the integral further. Hence $I_N(\tau_N(M_1),M_2)>0$, proving the claim.

\paragraph{The limiting intersection.}
The defining equation for $M_N$ is
\[
 \tau_N(M)=\frac{1}{M/\lambda-a},\qquad M/\lambda>a.
\]
The right side is strictly decreasing, so the intersection is unique. At $N=\infty$ take $\lambda=1$, $a=3/2$. Integrating the limiting expression in~\eqref{eq:joining-integrand} gives
\[
 I_\infty(t,M)=2M-F_M(t)\left(1+Mt-\frac{Mt}{d_M(t)}\right).
\]
With $M=3/2+1/t$, the certificate gives positive and negative signs, respectively, at $t=0.8945572104$ and $t=0.8945572105$. Thus the limiting intersection exists, with
\[
 0.8945572104<t_*<0.8945572105,\qquad M_*=\tfrac32+1/t_* .
\]

For each fixed $M>2$, eventually $M>q_N$ since $q_N\to2$ by its defining equation. The integrands in~\eqref{eq:joining-integrand} then converge uniformly on $[0,2]$. Testing $I_N$ on either side of its limiting interior zero gives $\tau_N(M)\to\tau_\infty(M)$. Take any fixed $2<M_-<M_*<M_+$. At $M_-$ and $M_+$ the two sides of the intersection equation have opposite orderings in the limit, and hence for all large finite $N$. The unique root $M_N$ lies between them. Shrinking the bracket proves $M_N\to M_*$, and the defining equation gives $\tau_N(M_N)\to t_*$.

Finally, pass to the limit in~\eqref{eq:bj-98} at $r=0$. We get
\[
 f_*:=\lim_{N\to\infty} f_{N,M_N}(0)
 =F_{M_*}(t_*)\left[1+\frac{M_*}{d_{M_*}(t_*)}\bigl(\exp(t_*)-1\bigr)\right].
\]
The function $F_M(t)$ decreases in $t$ and increases in $M$ for fixed $t<2$, by $F_M(2)=1$ and $\partial_M\partial_t\log F_M(t)=-(2-t)/d_M(t)^2$. Also $d_{M_*}(t_*)=3+t_*/2$. Bounding these factors on the certified bracket gives
\[
 e^{-2}<0.137884566<\frac{1}{2f_*-1}<0.137884568.
\]
\end{proof}

\subsection{Numerical comparison across dimensions}

For $m\ge3$ we can also compare with the positive root in~\cite[Theorem~1.2]{CS26} without numerical evaluation. Write $\alpha=e^{-2}$ and let $\xi=H/(1+A_m)=E_m/(1+E_m)$ be the mean of the two-point law. The mean of $R^G(h,2)$ is zero for their exponential weight. Applying~\cite[(6.3)]{CS26} and strict Jensen to $h^2/(1+h)$ on $[0,H]$ gives
\[
  (1+\alpha)\xi-\alpha+\frac{2\alpha}{m}\frac{\xi^2}{1+\xi}<0 .
\]
Multiplying by $1+\xi$ puts $\xi$ strictly below their positive root. The increasing map $x\mapsto x/(1-x)$ gives the strict comparison for $w_d$. For $d=3$, compare~\eqref{eq:E2-bracket} with $4/49$. The comparisons with the numerical bounds of~\cite[Proposition~D.1]{BJ26} follow directly from Theorem~\ref{thm:main}.

\begin{table}[ht]
\centering
\caption{Numerical comparison of the formulas for $w_d$ and $b_d$, rounded to the nearest six decimal places. CS denotes~\cite{CS26} and BJ denotes~\cite{BJ26}. The $M\to\infty$ column gives the formal limit of~\eqref{eq:bj-92} at fixed $d$, without assuming admissibility. Exact bounds appear in Theorems~\ref{thm:main} and~\ref{thm:bj-comparison}.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$d$ & CS 1.2 & BJ 9.2 & BJ 9.3 & BJ 9.3 & BJ D.1 & This paper & This paper \\
    & $w_d$ & $w_d$ & $M=M_N$ & $M\to\infty$ & $w_d$ & $w_d$ (upper) & $b_d$ (lower) \\
\midrule
$3$  & $0.081633$ & $0.098086$ & $0.092029$ & $0.085034$ & $0.083000$ & $0.079939$ & $0.920061$ \\
$4$  & $0.134057$ & $0.112634$ & $0.106399$ & $0.099982$ & $0.099000$ & $0.096774$ & $0.903226$ \\
$5$  & $0.134372$ & $0.119946$ & $0.113822$ & $0.108046$ & $0.107000$ & $0.106439$ & $0.893561$ \\
$6$  & $0.134563$ & $0.124386$ & $0.118395$ & $0.113125$ & ---        & $0.112202$ & $0.887798$ \\
$7$  & $0.134691$ & $0.127378$ & $0.121501$ & $0.116618$ & ---        & $0.116039$ & $0.883961$ \\
$8$  & $0.134782$ & $0.129532$ & $0.123751$ & $0.119168$ & ---        & $0.118780$ & $0.881220$ \\
$10$ & $0.134904$ & $0.132431$ & $0.126794$ & $0.122638$ & ---        & $0.122439$ & $0.877561$ \\
$41$ & $0.135238$ & $0.140468$ & $0.135325$ & $0.132419$ & ---        & $0.132416$ & $0.867584$ \\
$42$ & $0.135240$ & $0.140526$ & $0.135387$ & $0.132490$ & ---        & $0.132487$ & $0.867513$ \\
\midrule
$\infty$ & $0.135335$ & $0.142857$ & $0.137885$ & $0.135335$ & --- & $0.135335$ & $0.864665$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:comparison} compares the scalar estimates. Both relaxations leave a geometric question open. Can one prove $b_3>0.92006104948$, or $b_d>1-E_{d-1}$ for $d\ge4$? One possible direction is to quantify the geometric rigidity in~\cite[Section~8]{BJ26} in fixed dimensions. The dual measure in Section~\ref{sec:obstruction} and the two-point law at $\{0,H\}$ for $d\ge4$ give concrete examples against which to test proposed constraints.

\clearpage
\appendix

\section{Reproducible arithmetic certificate}\label{app:certificate}

The python script  \texttt{verify\_scalar.py} checks the finite numerical inequalities used in the proofs in Sections~\ref{sec:higher-exist}--\ref{sec:bj}, including the moment recurrence~\eqref{eq:moment-recursion} and the limiting intersection in Theorem~\ref{thm:bj-comparison}(c). It uses exact rational arithmetic from the Python standard library. The exploratory computations in Section~\ref{sec:discovery} and the rounded entries of Table~\ref{tab:comparison} are illustrative and are outside the certificate. The checks use four elementary operations.
\begin{enumerate}
  \item \emph{Exact polynomial moments of $g_m$.} For $0 \le j < m$, expanding $z^j = \sum_{i=0}^j \binom{j}{i}(1 - m)^{j-i}(m - 1 + z)^i$ reduces the $P_m$ part of $\int_a^b z^j g_m(z)\dd$ as a finite sum of exact rational power integrals with exponents $i - m - 1 \le -2$.
  \item \emph{Logarithm enclosures.} For rational $x \ge 1$, divide $x$ by $2^k$ so that $y = x/2^k \in [1, 2]$, set $w = (y - 1)/(y + 1) \in [0, 1/3]$, and bound the $\operatorname{artanh}$ series by a geometric tail:
  \[
    0 \le \log y - 2\sum_{j=0}^{15} \frac{w^{2j+1}}{2j + 1} \le \frac{2w^{33}}{33(1 - w^2)}.
  \]
  Adding $k$ times the same enclosure for $\log 2$ encloses $\log x$ with error at most $(k+1)\,2(1/3)^{33}/(33(1-1/9))$.
  \item \emph{Exponential enclosures} (used at $d=42$ and for the limiting comparison). For rational $x \ge 0$, halve $x$ until $y = x/2^k \le 1/4$, sum the degree-$16$ Taylor polynomial of $e^y$ with geometric remainder $y^{17}/(17!(1 - y/18))$, and square $k$ times.
  \item \emph{Cubic positivity.} For $a > 0$ and anchor $q > 0$, checking $b + 2aq > 0$ and $4(b + 2aq)d > (c - aq^2)^2$ certifies $ax^3 + bx^2 + cx + d \ge (b + 2aq)x^2 + (c - aq^2)x + d > 0$ for all $x \ge 0$.
\end{enumerate}

Run \texttt{python3 verify\_scalar.py} with Python 3.8 or later. A failed comparison raises an arithmetic error.

\textbf{The script is available by the author upon request.}

\section*{Use of artificial intelligence}
OpenAI's Astra and Gemini Neon assisted with the mathematical development of this paper, including the two-moment construction, the three-dimensional dual law and the analysis of the limiting joining point. It also helped draft and revise the text, review the arguments and write and run the arithmetic checks reproduced in Appendix~\ref{app:certificate}.

\end{document}